\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.52in,textheight=8.12in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Universal Computation in Tensor Rank and Subrank over Subrings of the Rationals},pdfauthor={},pdfsubject={Computability and multilinear algebra},pdfkeywords={tensor rank, tensor subrank, Hilbert's tenth problem, localization, tensor powers}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\indicator}{\mathbf{1}}
\newcommand{\chap}[1]{\clearpage\section{#1}}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small COMPUTABILITY \quad / \quad MULTILINEAR ALGEBRA}
\hfill{\small December 2026}\par
\vspace{9pt}{\color{sea}\hrule height 1pt}\vspace{12pt}
{\color{ink}\fontsize{23}{27}\selectfont\bfseries
Universal Computation in Tensor Rank and Subrank over Subrings of the Rationals\par}
\vspace{12pt}
{\color{sea}\sffamily\bfseries Abstract}\par\smallskip
One entry of a fixed binary array can encode two independent computations at once. One decides attainment of the flattening bound for tensor rank, the other attainment of the dimension bound for subrank. For every finite set of primes, chosen after the array, the tests over the rings obtained by inverting subsets of those primes can be any two monotone families of computably enumerable predicates. Both optima hold over every other unital subring of the rationals and also over every nonzero commutative local ring.
\par
The two tests persist under grouped products, even with unrelated auxiliary tensors subject to natural hypotheses. Equality witnesses recover prescribed outputs, with independent choices in the auxiliary directions. Rank and subrank each miss their one-copy bound by at most one. The two exponential rates always attain the bounds.
\par
The construction uses a short Pell solution, local representation by quadratic forms and a sieve for shifted primes. A common residue controls arbitrary simple bases. A second argument uses two rational points to complete a basis after that residue prime is inverted.
\par\vfill
{\sffamily\small\color{sea}\bfseries MSC 2020}\quad {\small 15A69, 03D25, 11U05, 11E25.}\par
\endgroup
\clearpage
\begingroup
\setlength{\parskip}{.05em}
\linespread{1.07}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Two questions about one integer}\label{sec:start}

Write down a three-dimensional array of zeros and ones. Circle one
of its zeros. We will put a positive integer $e$ there. After the
array is fixed, choose a finite list of primes. For any subset of
this list we allow denominators composed of its primes and ask two
questions.
\begin{enumerate}
\item Can the array be expressed as a sum of as few simple tensors
as its third flattening permits?
\item Can linear maps on the three indices carry the array to a
diagonal tensor as large as its first two indices permit?
\end{enumerate}

An answer can change from negative to affirmative when more primes
are allowed. A positive answer can be discovered by exhaustive
enumeration. These two observations give all the constraints on the
pairs of decision problems obtainable this way. The same array works
with arbitrarily many primes. Its dimensions, the circled position
and all the other entries stay fixed.

One might try to reconcile the two questions by taking large powers,
by first solving the problems locally, or by combining the array
with an auxiliary tensor that has good decompositions. We will
quantify what happens in each case. In particular one can know the
best exponential rates and have equality at every individual prime
while the one-copy answers at several smaller rings encode independent
computations.

\subsection{Notation}

All rings are commutative with identity different from zero. A
simple matrix is $xy^{\mathsf T}$ and a simple three-tensor is
$x\otimes y\otimes z$. For a tensor $T$ of format $m\times n\times r$
over a ring $D$, its rank $R_D(T)$ is the least $s$ for which
\[
 T=\sum_{i=1}^s x_i\otimes y_i\otimes z_i
\]
with vectors over $D$. The empty sum is allowed. Write
$\Delta_h=\sum_{i=1}^h e_i^{\otimes3}$ in the three coordinate
modules of rank $h$. The subrank $Q_D(T)$ is the greatest $h$ for
which there are matrices $L,M,N$ over $D$ with $h$ rows such that
\[
 (L\otimes M\otimes N)T=\Delta_h.
\]
We call the three maps a restriction. The zero target is allowed.
Over a field these definitions are the usual notions of tensor rank
and subrank. We will explicitly keep track of divisibility when
using them over rings.

The third slices of $T$ are its matrices obtained by fixing the
third index. Vectorize each and form a matrix with the resulting
vectors as columns. This third flattening is \emph{split} if it has
a left inverse over the indicated ring. Define the other two
flattenings by permuting modes. A split third flattening gives
$R_D(T)\ge r$ by reduction to any residue field. The same reduction
gives $Q_D(T)\le\min(m,n,r)$ without any splitness assumption.

Throughout the paper $\boxtimes$ denotes the grouped tensor product.
For example
\[
 (T\boxtimes Z)_{(i,i'),(j,j'),(k,k')}
      = T_{ijk}Z_{i'j'k'} .
\]
Products written with $\otimes$ between entire three-tensors also
have this grouping. Entangled vectors in each enlarged mode are
allowed in a decomposition or restriction. Write $T^{[a]}$ for $a$
copies grouped in this way.

For any set $U$ of rational primes, let
\[
 D_U=\Z[1/p\mid p\in U]\subseteq\Q.
\]
A reduced fraction belongs to $D_U$ exactly when all primes in the
denominator belong to $U$. Every unital subring of $\Q$ is of this
form. Indeed, if it contains $a/b$ in lowest terms, a B\'ezout
identity for $a,b$ puts $1/b$ in the ring. Multiplication by integers
then gives the required reciprocals.

\subsection{The prescription theorem}

A relation is computably enumerable, abbreviated c.e., when an
algorithm lists its elements, allowing repetitions. We use integers
as inputs, encoded by signs and absolute values. One can replace a
tuple of such inputs by a single input using any effective pairing
with computable inverse. We write $\N=\{0,1,\ldots\}$.

\begin{definition}
A prescription consists of a finite prime set $S$ and two lists
of c.e.\ sets
\[
 (A_U)_{U\subseteq S},\qquad (B_U)_{U\subseteq S}
 \quad\text{in }\Z .
\]
Each list is monotone under inclusion, so that $U\subseteq V$
implies $A_U\subseteq A_V$ and $B_U\subseteq B_V$. For every
$U\not\subseteq S$ extend the convention by $A_U=B_U=\Z$.
\end{definition}

\begin{theorem}[Joint universality]\label{thm:main}
There exist absolute integers $r>n>1$, a binary tensor $T_0$ of
format $n\times n\times r$ and a coordinate unit $E_*$ at a zero
of $T_0$ such that the pencil
\[
             T(e)=T_0+eE_*
\]
has the following properties. Its flattenings have integral left
inverses independent of $e$. Given any prescription, one can
compute an injection $x\mapsto e(x)$ into the positive integers
with
\begin{align*}
 R_{D_U}(T(e(x))) &= r+\indicator_{x\notin A_U},\\
 Q_{D_U}(T(e(x))) &= n-\indicator_{x\notin B_U}
\end{align*}
for every $U$, including infinite sets. For every encoded input
the rank and subrank are $r$ and $n$ over every nonzero local ring
and every nonzero finite commutative ring.
\end{theorem}

The map is effective from indices of the enumerators. It never
needs to decide their monotonicity. Without that promise the
construction uses the union of the sets indexed by subsets of $U$.
No estimate polynomial in the input encoding length is asserted.
The large auxiliary integers used to choose $e$ are allowed to
depend on the entire finite list of programs.

\begin{theorem}[Product tests]\label{thm:prod}
Fix an encoded input, write $T=T(e(x))$ and work over any $D_U$.
For each auxiliary tensor $Z$ with $c$ split third slices, and
each auxiliary tensor $Z'$ of format $m\times m\times c'$,
\begin{align*}
 R(T\boxtimes Z)=rc
 &\ \Longleftrightarrow\ x\in A_U\ \text{and}\ R(Z)=c,\\
 Q(T\boxtimes Z')=nm
 &\ \Longleftrightarrow\ x\in B_U\ \text{and}\ Q(Z')=m .
\end{align*}
All dimensions here are positive. The second assertion requires
no splitness of $Z'$. For an arbitrary list of $k\ge1$ encoded
inputs the two tests at $r^k,n^k$ are exactly the conjunctions
of the corresponding tests on the individual factors. The
prescriptions and prime sets may vary between factors.
\end{theorem}

\begin{theorem}[Rates]\label{thm:rate}
For every list $T_1,\ldots,T_k$ of encoded tensors and every $D_U$,
writing $L=T_1\boxtimes\cdots\boxtimes T_k$, one has
\[
 r^k\le R(L)\le \binom{2k+2}{2}r^k,\qquad
 \frac{n^k}{k+1}\le Q(L)\le n^k .
\]
In particular the $k$th roots approach $r,n$ respectively,
uniformly over the input lists and coefficient rings in this statement.
\end{theorem}

\subsection{Two refinements}

There is an output version. Replace a yes instance by a nonempty
set of possible outputs, with a c.e.\ graph and with the same
inclusion condition on output sets. The optimal witnesses then
carry the output values. Section~\ref{sec:witness} describes the
decoding and independent choices available in the product theorems.

We also study denominators before localization. At a fixed prime
$p$, the sequence
\[
             R_\Z(T),\ R_\Z(pT),\ R_\Z(p^2T),\ldots
\]
is nonincreasing. Its eventual value equals $R_{\Z[1/p]}(T)$,
since finitely many factors of an optimal decomposition can be
cleared by a common power of $p$. We will construct a computable
family with initial rank $r+1$ on which the first index
attaining $r$, when it exists, has no total computable upper
bound in the input.
In fact the index can be computed exactly from a minimum over
program outputs. The analogous index for each grouped power
is the one-copy index multiplied by the exponent.
Section~\ref{sec:clear} gives a multivariate form of this law.

The successful inputs form a c.e.\ domain. A total algorithm
restricted to a computable list of known successes could simply
search for witnesses. The nonexistence assertion concerns a total
bound defined even on inputs whose localization fails.

\chap{Scope and earlier work}\label{sec:prior}

\subsection{Complexity and the coefficient domain}

The basic dictionary between bilinear algorithms and spanning
families of simple matrices goes back to Brockett and Dobkin~\cite{BD}.
Gonzalez and Ja'Ja'~\cite{GJ} consider restrictions on arithmetic
constants. Binary entries in the array do not impose a sign or
size condition on the coefficients of the algorithms considered
here.

For growing formats, H{\aa}stad~\cite{Hastad} proved NP-completeness
over finite fields and hardness over the rationals. The survey
and results of Hillar and Lim~\cite{HL} place these questions
among other computational problems about tensors. Related linear
algebra problems are discussed by Buss, Frandsen and
Shallit~\cite{BFS}.

The connection to matrix completion is particularly important.
Derksen~\cite{Derksen,Derksen2} gives reductions between completion
and tensor rank. In one useful field formulation one starts with
a matrix $M$ and $s$ independent simple matrices $M_i$.
The rank of the tensor of those $s+1$ slices is
\[
  s+\min_{u_1,\ldots,u_s}
    \rank\left(M+\sum_i u_i M_i\right).
\]
One direction follows by writing the displayed matrix as a sum of
simple matrices and absorbing its correction into the other slices.
For the converse, from any simple spanning list choose $s$ elements
on which the coefficient matrix expressing the $M_i$ has a
nonsingular minor. Add a suitable linear combination of the $M_i$
to $M$ to kill those $s$ coefficients. The residual matrix uses
at most the remaining terms. This proof explains precisely where
a nonunit minor can interfere with descent to a ring.

Schaefer and \v{S}tefankovi\v{c}~\cite{SS} treat tensor realization
spaces and existential decision problems. Shitov~\cite{Shitov}
relates tensor rank over integral domains to polynomial solvability,
including undecidability over $\Z$. See also his later work on
rank computation~\cite{Remarks}. Our construction uses the
classical Diophantine representation theorem directly to specify
the input set. No undecidability of polynomial solvability over
$\Q$ is assumed. On the encoded inputs both tensor bounds over
$\Q$ have affirmative answers.

\subsection{A prior one-entry construction}

An earlier manuscript contributed by Ganz~\cite{OneEntry} gives a sparse
integral rank construction with one changing entry. For that
family a failure adds just one term even in mixed grouped products.
Every strictly larger unital subring of $\Q$ already permits the
optimal rank. The use of a rigid normalized product and of a
residue to bound the number of pivot columns is related to that
construction.

Here a prime cannot be chosen once for all inputs. A prescribed
finite list may include it, and rank may have to fail when it is
inverted. A prime chosen anew must have three properties.
\begin{enumerate}
\item It lies outside the programming list.
\item All rational products at the first pivot have the same
normalized reduction there, including the ones coming from the
additional alternatives of the equations.
\item Inverting this prime itself must permit a simple basis, no
matter what either program says.
\end{enumerate}
The prime and the ring over which we test optimality play
different roles. In particular failure over $\Z$ will never
be detected as failure over a single local ring. We use rational
points that need several denominators, although their common
reduction is integral at the designated prime.

The second problem, subrank, requires a different part of the
construction. A family of simple matrices spanning a prescribed
space may be quite redundant from the point of view of completing
two vector bases. We impose a pattern of private rows and columns
so that all but one pair of directions is forced for subrank.
For background on subrank over fields, including its relation to
generic tensors, see Derksen, Makam and Zuiddam~\cite{DMZ}.
Our subrank claims are arithmetic statements about particular
integer arrays.

\subsection{Product and growth questions}

Tensor rank need not be multiplicative even over fields
\cite{CJZ}. Asymptotic invariants and their interaction with
restriction have a long history, including Strassen's asymptotic
spectrum~\cite{Strassen}. Sheshadri~\cite[Theorem 4.1]{Sheshadri}
gives a localization formula for asymptotic rank in a general
ring setting. We give elementary bounds for both invariants on
finite products. We also calculate the effect of multiplying a
tensor by a scalar whose prime factors lie in a specified list.

The following distinctions are important in reading the results.
\begin{itemize}
\item We decide neither arbitrary tensor rank nor arbitrary
subrank from a list of local questions. The restricted inputs
already separate the global questions from those local data.
\item In the joint construction the exact formulas with errors
of at most one concern a single copy. At a product we decide
mathematically when the two extremal equalities hold. A failed
product can have a larger defect.
\item A polynomial in this paper representing an arbitrary program
is a fixed mathematical description. The existence proofs do
not give a small format or a practical algorithm for finding
the prime used in a particular encoding.
\end{itemize}

\subsection{Organization}

We first isolate the two linear algebra tests, including the parts
of the argument that are valid over rings with zero divisors.
Next we design the equations and put them into a single split
space of matrices. The proofs of Theorems~\ref{thm:main}
and~\ref{thm:prod} conclude in Section~\ref{s:6}. The two methods
for the rate calculation also give estimates before taking roots.

In the second half we use the construction to transmit outputs
and to determine the denominators needed to realize the rank
bound. A second version of the arithmetic argument removes the
prime-distribution estimates at the cost of a weaker product
statement. We give the details of the distinction so that the
analytic input can be located in the proof. We finish with
lower bounds for integral witness heights that hold uniformly
over the choice of a positive power.

\chap{The two extremal tests over rings}\label{sec:structure}

Let $F$ be a flattening with $c$ columns. Regard its column module
as a submodule $V$ of a matrix module. Write $M_{ij}(D)$ for the
module of $i$ by $j$ matrices. We reserve $E_{ij}$ for individual
matrix units, with the ambient sizes determined by the context.

\subsection{Spanning and basis tests}

\begin{lemma}[Equality in rank]\label{lem:basis}
If the third flattening splits then rank $c$ is equivalent to the
existence of a basis of $V$ consisting of simple matrices. Every
length-$c$ decomposition supplies such a basis. Each of its
matrices has entries generating the unit ideal of $D$.
\end{lemma}
\begin{proof}
A decomposition expresses the flattening in the form $F=LY$
where $L$ lists vectorized simple matrices and each row of $Y$
is a transposed third vector. A left inverse $J$ of $F$ gives
$JLY=I_c$. If $Y$ is square, multiplicativity of determinants
makes $\det Y$ a unit. By the adjugate identity $L=FY^{-1}$,
which proves the basis claim. Each column of $L$ has a linear
functional taking value one on it, supplied by the corresponding
row of $YJ$. Conversely, given the simple basis take for $Y$ the
coordinates of the original slices in it.
\end{proof}

We call a vector or matrix \emph{primitive} if its coordinates
generate the unit ideal. A primitive simple matrix has primitive
left and right vectors, since each entry lies in the coordinate
ideal of either vector. An element of a free module with a
specified basis is primitive exactly when some linear functional
takes it to one. Thus primitive vectors stay primitive under
split inclusions. The analogous statement for arbitrary injections
is false, as multiplication by two on $\Z$ shows.

\begin{lemma}[Equality in subrank]\label{lem:diag}
Let the matrix slices have size $m\times m$. Then subrank $m$
is equivalent to the presence in their span of $m$ products
\[
  f_tg_t^{\mathsf T},\qquad 1\le t\le m,
\]
with both $(f_t)_t$ and $(g_t)_t$ bases of $D^m$. No condition
on independence of the given slices is required.
\end{lemma}
\begin{proof}
A restriction to $\Delta_m$ gives slice combinations $H_t$ and
two square matrices $L,M$ with
\[
           L H_t M^{\mathsf T}=E_{tt}.
\]
Summing gives the identity on the right, so $L,M$ are invertible
by determinants. Set $f_t=L^{-1}e_t$, $g_t=M^{-1}e_t$.
Conversely the two inverse basis changes and the coefficients of
the indicated combinations give the three restriction maps.
\end{proof}

\begin{example}
The matrix units $E_{11}$ and $E_{12}$ are independent simple
matrices and form a split list. Every linear combination has its
left image in the first coordinate line. Thus the tensor has rank
two and subrank one. In contrast the pair $E_{11},E_{22}$ has
the same rank and full subrank. The first equality in our
construction will be decided by simple \emph{spanning} columns
and the second by which directions appear in those columns.
\end{example}

\subsection{Two elementary descent tools}

Let $D\subseteq\Q$ be a unital subring. For a tensor over $D$,
extension to $\Q$ preserves every witnessed upper bound on rank
and every witnessed lower bound on subrank. The converses require
work. We will use two elementary implications repeatedly.

\begin{lemma}[Clearing a primitive factor]\label{lem:pr}
Let $H$ be a primitive matrix over $D$ and $L$ a rational matrix.
If $L\otimes H$ has entries in $D$ then $L$ has entries in $D$.
If $L$ is a rational outer product whose $(i,j)$ entry is one,
it factors over $D$ with both corresponding vector entries one.
\end{lemma}
\begin{proof}
Choose a $D$-linear combination of the entries of $H$ equal to one.
For each entry $z$ of $L$ the same combination of the products
$zH_{uv}$ gives $z$. In the second assertion the product of
column $j$ and row $i$ of $L$ equals $L$, by the vanishing of its
two-by-two minors.
\end{proof}

\begin{lemma}[Testing a block at a prime]\label{lem:test}
Suppose $q\notin U$ is prime, $D=D_U$, and $v_1,\ldots,v_l$ are
columns of a split inclusion into $D^N$. If after reduction at
$q$ a subset of them lies in a space of dimension $d$ over
$\F_q$, the subset has size at most $d$.
\end{lemma}
\begin{proof}
Send a fraction to its numerator times the inverse of its denominator
modulo $q$. This ring map preserves the left inverse and hence
column independence.
\end{proof}

Here and below the local ring $\Z_{(q)}$ consists of the fractions
whose reduced denominator is prime to $q$. If a rational expression
is $q$-integral, its reduction can be taken in this ring even
when its other denominators are unavailable in $D_U$.

\subsection{How one column can hide a nonunit}

Over a field, to replace one basis element when the other basis
elements are already simple, a simple matrix with nonzero
coefficient in that direction suffices. Over $\Z$ consider
the coordinates
\[
       v=(3,1)^{\mathsf T},\quad
       w=(5,2)^{\mathsf T}\quad\text{in }\Z^2 .
\]
They form a basis, although neither first coordinate is a unit.
A proof from the existence of a simple basis to a normalized
solution must rule out such behavior among the possible simple
columns. Requiring that nonzero first coordinates be divisible
by one fixed prime would rule it out but would also prevent
local solvability there.

Instead, write a candidate with pivot $a\ne0$ as $aX$ with $X$
rational and pivot one. If the normalized matrices $X$ are all
integral at $q$ and have the same reduction, columns of a simple
basis with nonzero pivot are all collinear modulo $q$.
Lemma~\ref{lem:test} then permits just one. The primitivity of
the pivot functional on the entire module makes the one surviving
pivot a unit. This use of a common reduction is compatible with
the existence of a normalized solution over $\Z_{(q)}$ itself.

When an auxiliary tensor is present, the same idea replaces a
line by a space of dimension the number of auxiliary slices.
The essential extra condition is that a rational simple column
with a nonzero block must split across the two tensor factors.
An arbitrary simple matrix in grouped modes need not have this
property.

\chap{Design of the local tests}\label{sec:arithtools}

We explain the arithmetic requirements before giving the two
systems of equations. In an integral representation of a program
one can use a Diophantine polynomial in several unknowns. Over
$D_U$ those same unknowns could acquire new denominators. One
difficulty is forcing them to remain integral at a variable
finite set of primes. A second is allowing one distinguished
reciprocal, without which even the intended program may be unable
to select a branch. A third is imposing a congruence on all the
rational points of one of the systems, including its auxiliary
variables.

\subsection{Valuations and binary norms}

For a rational number $v\ne0$ write $\ord_p v$ for the exponent
of $p$ in its numerator minus that in its denominator, and put
$\ord_p0=+\infty$. At odd $p$ the leading unit of a nonzero
$v$ is the reduction of $p^{-\ord_p v}v$ in $\F_p^\times$.
We use the same convention in the completion $\Q_p$, whose ring
of integers is $\Z_p$. The following two elementary observations
explain the tests used below.

\begin{lemma}\label{lem:binary}
If $p$ is odd and $a$ is a $p$-adic unit with nonsquare residue,
then for $(x,y)\ne(0,0)$ in $\Q_p^2$ one has
\[
  \ord_p(x^2-a y^2)=2\min(\ord_p x,\ord_p y).
\]
If $b$ has valuation one, then
\[
 x^2-a y^2+bz^2
\]
has valuation the minimum of the three individual valuations.
When its value is nonzero and has odd valuation, its leading
unit is the leading unit of $b$ times a square.
\end{lemma}
\begin{proof}
Divide $x,y$ by their highest common power of $p$. At least
one is now a unit and their binary norm is nonzero modulo $p$.
This proves the first formula. In the ternary form the binary
norm has even valuation when nonzero, whereas $bz^2$ has odd
valuation when nonzero. The term of lower valuation determines
the leading unit.
\end{proof}

In particular, replacing $z$ by a variable hidden in an arbitrary
rational parametrization does not destroy the obstruction. If a
target of odd valuation has the wrong leading class, multiplying
it by any nonzero square leaves both the parity and that class
unchanged. If the target is integral, the minimum-valuation formula
forces all three variables integral at $p$, including $z$ since
$1+2\ord_p z\ge0$ implies $\ord_p z\ge0$.

\begin{lemma}\label{lem:dyadic}
If $v$ is rational of negative valuation at two, then $1+7v^4$
is not a sum of three rational squares. If $v$ is integral at
two the same number is a sum of three squares over $\Q_2$.
\end{lemma}
\begin{proof}
For the negative case divide through by $v^4$. The new target
is congruent to seven modulo eight in $\Z_2$. If a representing
triple has a negative valuation, clear its smallest power of
two. There must be an odd coordinate and the sum of three
squares must vanish modulo four. Since each square contributes
zero or one this is impossible. An integral triple cannot sum
to seven modulo eight, since the possible residues of a square
are zero, one and four.

A unit in $\Z_2$ congruent to one modulo eight is a square.
For instance lift an odd square root modulo $2^k$ for $k\ge3$
by adding zero or $2^{k-1}$ to correct the next bit. The changes
tend to zero and give a root in the completion. This handles
even $v$. For odd $v$ we have $v^4\equiv1\bmod16$, so the
target has valuation three. Divide by four. A number of valuation
one has residue two or six modulo eight. Subtract one in the
first case and five in the second, leaving a unit square.
Both subtractions are sums of at most two squares. Multiplying
the representation by four finishes the proof.
\end{proof}

\subsection{From local values to rational and integral witnesses}

Here are the representation results we use. The rational
local-to-global theorem for quadratic forms~\cite{Serre} says that
a nonsingular rational quadratic form has a nontrivial zero over
$\Q$ if it does over $\mathbb R$ and every $\Q_p$. Applied to
$F(x)-Ht^2$, for $H\ne0$, it gives rational representation by
$F$ provided a rational isotropic $F$ represents all rational
values. We recall that elementary implication. For a nonzero
isotropic vector $u$ choose $v$ with
\[
 B(u,v)=1,\qquad B(u,v)=F(u+v)-F(u)-F(v).
\]
Then $F(v+zu)=F(v)+z$, which gives every value. The same argument
works over each completion. It handles the possibility that the
last coordinate of a homogenized solution vanishes.

For an odd prime where three diagonal coefficients are units,
the ternary form is isotropic over $\Q_p$. Set the third
coordinate to one. For any target, the two sets of scaled
squares in $\F_p$, one translated and reflected, each have
$(p+1)/2$ elements. They intersect. The derivative in the third
coordinate is nonzero, giving a $p$-adic lift by correcting
one digit at a time. In particular the form represents any
integral target with at least one unit coordinate. We use the
same argument to obtain local representations by a quaternary
form containing this ternary form.

For integrality we use the following precise external input
\cite[Section 3.1]{Hanke}. For a fixed positive definite integral
quadratic form in four variables and fixed bounds on the
valuations at its anisotropic primes, every sufficiently large
positive integer represented everywhere over the local integer
rings and meeting those bounds is represented over $\Z$.
An anisotropic prime is one where the quadratic form has no
nontrivial zero over the local field. See also~\cite{SP} for
the primitive formulation. In our application the possible
anisotropic primes all divide $2N$ and the targets are units
at all those primes. No uniformity in the coefficients of the
form is needed.

The relation between the two representation statements is
important. A rational solution of a ternary test by itself may
have denominators at unexpected places. We homogenize using
a variable whose possible integral values are divisible by
arbitrarily prescribed integers. The quaternary theorem will
certify the supply of such multipliers. The use of a positive
definite form will also ensure that zero is unavailable as
a multiplier even on unprescribed rational solutions.

\subsection{Computability of the construction}

The input encoding has two different uses of existence theorems.
For the mask of allowed primes a search must finish for every
well-formed tuple. The proof gives infinitely many choices and
all the conditions tested in the search are decidable. For a
program accepting its input, witnesses only need to exist and
can be found by enumeration on positive instances. The latter
search is never used to compute the parameter $e$.

Likewise the quaternary theorem need not supply a computable
bound uniform over all the leading coefficients. Given $N$ and
a desired divisor, the finitely many integral equations for
the clearing variables can be checked on larger and larger
boxes. The proof that the search terminates comes from the
representation theorem and Pell's equation. This distinction
will matter again for the size of certificates.

\chap{Encoding the programs}\label{s:1}

In this section $A_U$ and $B_U$ are the domains of output
relations $\mathcal A_U,\mathcal B_U\subseteq\Z^2$. Each fibre is a set of integer outputs. To get only
sets as in Theorem~\ref{thm:main}, allow just $o=0$ on a successful
input. Use inclusion of the entire relations as the monotonicity
condition. The system will keep the output and the subset that
justified it. In the first system the output also determines the
power of a denominator.

\subsection{One distinguished prime}

Let $h\ge1$ be an injective effective tuple code of $S$, both lists of output programs and $x$, with decidable syntax. Choose $r_0$ the least prime greater than 5 outside $S$. Form the odd integer $B$ with prime exponents

\begin{itemize}
\item one at each odd member of $S$,
\item three at every other odd prime at most 5,
\item $h+3$ at $r_0$, and zero elsewhere.
\end{itemize}

Put $b=2B$. Choose $u$ positive and form

\begin{equation*}
\begin{gathered}
q=1+2B^2u,\qquad e=2uq,\qquad a=1+u b^2,\\
m_1=e-1,\qquad m_2=(e-1)^2+4.
\end{gathered}
\end{equation*}

Take $u\equiv1\bmod8$ if $2\in S$ and $u\equiv5\bmod8$ otherwise. Then $e$ is respectively 6 or 14 modulo 16. At every odd $p\mid B$ prescribe $2u$ modulo $p$ to be a nonsquare $t$ with $(t-1)^2+4\ne0$. Use $2,3$ at $3,5$ respectively. At larger primes there are at least three nonsquares and at most two exclusions. Thus $e$ is nonsquare at every odd member of $S$. The odd integers $m_1,m_2$ are mutually coprime and prime to $e$ and all members of $S$, using $5\nmid e$.

In addition require $q$ prime and $u$ squarefree with every prime divisor one modulo four. The lemma below proves existence. Then $e$ is squarefree with exactly one prime factor three modulo four, namely $q$, outside $S$. Take the first such $u$ large enough for $2\le a<e$, by exhaustive search.

\subsection{A shifted-prime lemma}

\begin{lemma}\label{lem:sieve}
Let $C=2B^2$, $D=8\prod_{p\mid B}p$ and take any reduced class $a_*\bmod D$ with $a_*\equiv1\bmod4$. There are arbitrarily large squarefree $u\equiv a_*\bmod D$ with every prime divisor one modulo four and $1+Cu$ prime.

\end{lemma}
\begin{proof} Write $\chi$ for the nonprincipal character modulo four and $\rho(v)=\sum_{d\mid v}\chi(d)$. This is a nonnegative multiplicative function vanishing precisely when some prime three modulo four occurs to odd exponent. In particular $\rho(C)>0$. For $X/2<u\le X$ in the specified class and $p=1+Cu$ prime, use weight $\rho(p-1)=\rho(C)\rho(u)$. Write $N=1+CX$ and $L=\log N$. All constants may depend on $B$.

We use two classical estimates. The Bombieri--Vinogradov theorem~\cite{BV} gives for every fixed $A>0$ a $J$ such that the sum over moduli $h\le\sqrt N/L^J$ of

\begin{equation*}
\max_{y\le N,\ (b',h)=1}
\left|\pi(y;h,b')-\operatorname{Li}(y)/\phi(h)\right|
\end{equation*}

is $O_A(N/L^A)$, with $y\ge2$. Here $\pi(y;h,b')$ counts primes through $y$ in the class $b'\bmod h$, $\phi$ is Euler's totient and $\operatorname{Li}$ integrates $1/\log t$ from two. This prime-counting version follows also by partial summation from the weighted version, increasing $J$ to absorb prime powers. For any fixed $\omega>0$, put $Y=\sqrt N/L^\omega$. By Hooley's estimates in the form recorded by Dimitrov~\cite[Lemmas 15--16]{Dimitrov}, the middle sum

\begin{equation*}
M(p)=\sum_{\substack{d\mid p-1\\ Y<d<N/Y}}\chi(d)
\end{equation*}

has second moment over $p\le N$ at most $O(N(\log L)^7/L)$ and is supported on at most $O(N(\log L)^3/L^{1+\delta})$ primes for some $\delta>0$. Thus its total absolute value is $o(N/L)$. Below choose $A=10$ and $\omega>J+6$.

For a fixed squarefree $\ell$ prime to $D$ impose also $\ell^2\mid u$. Denote the total weight by $W_\ell$. For the short divisors $d\le Y$ contributing to the weight write $d=d_1d_2$ with $d_1\mid B^2$ and $(d_2,D)=1$. This is exact for odd divisors since $(u,D)=1$. The prime is in one reduced class modulo $CD[d_2,\ell^2]$, where brackets mean lcm. Indeed $u$ is in one class modulo $D[d_2,\ell^2]$ by CRT and $1+Cu$ is prime to this enlarged modulus and to $C$.

For the long odd divisors $d\ge N/Y$ replace $d$ by $(p-1)/(2d)$. This preserves $\chi$ since $B^2u\equiv1\bmod4$. The new divisor is short with cutoff $(p-1)Y/(2N)$. For each fixed new divisor the cutoff imposes only a lower bound on $p$, so the maximal endpoint version of Bombieri--Vinogradov applies to both short sums. A modulus occurs at most $3^{\nu(\ell)}$ times per $d_1$ per sum, where $\nu$ counts distinct prime factors, by the possible exponents in $d_2$.

Consequently, writing $I_X=(1+CX/2,N]$, the two main terms together are

\begin{equation*}
\frac1{\phi(CD)}\int_{I_X}
\sum_{d_1\mid B^2}\chi(d_1)
\left(F_\ell(Y/d_1)+F_\ell((t-1)Y/(2Nd_1))\right)
\frac{dt}{\log t},
\end{equation*}
where
\begin{equation*}
F_\ell(H)=\sum_{\substack{d\le H\\(d,D)=1}}
\frac{\chi(d)}{\phi([d,\ell^2])}.
\end{equation*}

Here $W_\ell$ equals this expression up to $o(N/L)$ including the middle range. Endpoint equalities in prime counts are handled by left limits.

We detail the convergence used in evaluating this integral. For $\ell=1$, use $d/\phi(d)=\sum_{j\mid d}\mu^2(j)/\phi(j)$. The partial sums of $\chi(k)/k$ restricted to $(k,D)=1$ are bounded and converge to a positive constant by finite inclusion-exclusion and the alternating series for $\pi/4$. Hence $F_1(H)$ tends to a positive limit $F$ by absolute convergence of the outer series with weights $\mu^2(j)\chi(j)/(j\phi(j))$, whose product has positive factors. Excluding finitely many additional primes has the same effect as dividing the limit by their local factors

\begin{equation*}
f_p=\sum_{i\ge0}\chi(p)^i/\phi(p^i).
\end{equation*}

Indeed the ratio follows from the two preceding series, or by summing first over powers of the excluded primes. When excluding just one further prime $p$, the bound for the partial sums is uniform in $p$ by subtracting the multiples of $p$ from the inner character series.

Splitting off powers of primes dividing $\ell$ now gives

\begin{equation*}
F_\ell(\infty)=F\prod_{p\mid\ell}g_p/f_p,\qquad
g_p=\sum_{i\ge0}\chi(p)^i/\phi(p^{\max(i,2)}).
\end{equation*}

For odd $p$, $0<g_p<f_p$ and $g_p\ll p^{-2}$ by the geometric tails. In fact the first three terms in $g_p$ sum to $(2+\chi(p))/\phi(p^2)$, and $f_p-g_p=1-1/\phi(p^2)+\chi(p)(1/\phi(p)-1/\phi(p^2))$. The uniform partial sum bound also gives $|F_p(H)|\ll p^{-2}$ for every $p\nmid D$ by summing the absolute local coefficients. Both cutoffs in the integral tend uniformly to infinity. Hence

\begin{equation*}
W_\ell\sim \frac{2\rho(C)F}{\phi(CD)}
\left(\int_{I_X}\frac{dt}{\log t}\right)
\prod_{p\mid\ell}g_p/f_p .
\end{equation*}

By finite inclusion-exclusion the weight avoiding all prime squares in $u$ through any fixed bound $P$ has a main coefficient bounded below independently of $P$, since $\prod_{p\nmid D}(1-g_p/f_p)>0$.

For clarity we bound the square tail without assuming uniformity of this asymptotic. Sum $W_\ell$ over primes $P<\ell\le L^2$, $\ell\nmid D$. The integrals above total $O((N/L)\sum_{\ell>P}\ell^{-2})$ by the uniform bound. The progression errors total $O(N/L^8)$ since there are at most $L^2$ choices and all moduli are at most $CD Y L^4\le\sqrt N/L^J$. To bound the repeated middle ranges let $h(p)$ count primes $\ell\le L^2$ with $\ell^2\mid p-1$. Then $\sum_{p\le N}h(p)^4\ll N/L$. Indeed expand over ordered quadruples. Their lcm of squares is at most $L^{16}$, and the count in the class one modulo each such $h$ is $O(N/(\phi(h)L))$ by the same theorem with, for example, $A=20$. Summation converges after grouping repetitions since $\sum_\ell1/\phi(\ell^2)<\infty$. H\"older with exponents $2,4,4$ on $|M|,h$ and the support indicator gives $\sum |M(p)|h(p)=o(N/L)$.

Finally $\rho(\ell^2v)\le3\rho(v)$ for primes $\ell$, and $\sum_{v\le H}\rho(v)\ll H$ by summing the divisor formula with the bounded character sums on the inner divisors. Thus squares of primes above $L^2$ cost $O_B(X/L^2)$ even without primality. Take $P$ large and then $X$ large to retain positive weight on squarefree $u$. Such $u$ have only the required prime factors. This proves the lemma.
\end{proof}

\subsection{Recovering the second integer}

Impose

\begin{equation}
a^2-eb^2=1,\qquad a\ge2,\qquad a<e,\qquad b\ge1 .
\label{eq:aux1}
\end{equation}

Use Lagrange's four-square theorem~\cite{Pell} to encode the inequalities by four-square sums for $a-2,e-1-a,b-1$. In $D_U$ for $U\subseteq S$, $a,b$ must be integers. At odd primes allowed in denominators this follows by nonsquareness of $e$ and at two by its odd valuation. In either case negative valuation of a term would be impossible in the norm equation. Thus the witnesses to inequalities need only certify the indicated real signs. Integral values satisfying the bounds admit integral witnesses.

There is a unique positive integral pair in these bounds. The positive norm-one units greater than one are powers of the smallest such unit, by division between consecutive powers. The smallest has first coordinate $a_0$ satisfying $a_0^2\ge e+1$, so its square already has first coordinate $2a_0^2-1>e$. Our chosen pair satisfies \eqref{eq:aux1} by expansion. From $B=b/2$ one recovers $h$ by its unique exponent above three, proving injectivity.

\subsection{Denominators with controlled witnesses}

We need an equation giving nonzero denominators divisible by arbitrary integers, while keeping every rational witness integral at certain primes. For a positive even squarefree integer $N$ use

\begin{equation}
A^2-Nd^2=1,\qquad z_1^2+z_2^2+Nz_3^2+Nz_4^2=1+8N(A-2).
\label{eq:aux2}
\end{equation}

Every rational solution has $d\ne0$ by positivity. At every prime $q\mid N$ with $q\equiv3\bmod4$ all six coordinates are integral. Indeed the two terms of the first norm have different valuation parity, and the second form groups into pairs with different valuation parity since $-1$ is nonsquare.

For any positive integer $m$ there are integral solutions with $m\mid d$. Take arbitrarily high powers of a nontrivial positive Pell unit greater than one that reduce to one modulo $m$, using Pell's theorem~\cite{Pell} and the finite unit group modulo $m$. The target of the second form tends to infinity and is a unit square at every prime dividing $2N$. At other primes the first three terms already represent every residue primitively. Fix the third variable to one and intersect two translated square sets of size $(p+1)/2$, then lift by a nonzero derivative. The quaternary representation theorem~\cite[p.~8]{Hanke} (see also~\cite[slides 4--5]{SP}) gives integral representation for all sufficiently large such targets.

Consequently a test

\begin{equation}
F(l,m,n)=d^2 H(v)
\label{eq:aux3}
\end{equation}

with fresh witnesses of \eqref{eq:aux2} admits integral auxiliary coordinates whenever the ternary form represents $H(v)$ rationally, by clearing a common denominator. Conversely a rational test solution gives rational representation.

\subsection{Main predicates}

Use one fixed polynomial per direction $C=A,B$, writing
$\mathcal C$ for the corresponding relation. Given $(e,m,o)$,
require that the recovered pair from \eqref{eq:aux1} yield a valid code,
that the code reconstruct precisely $e$ by the prescribed search,
and that some $V\subseteq S$ satisfy
\[
       m=\left(\prod_{p\in V}p\right)^{1+|o|},
       \qquad (x,o)\in\mathcal C_V .
\]
For $V=\varnothing$ the product is one, irrespective of $o$.
This is a c.e.\ relation. The candidate $(a,b)$ is found by bounded
integer search, the syntax is decidable and all required
enumerations can be dovetailed. The Diophantine representation
theorem~\cite{DPR,Mat,Davis,Poonen} gives
\[
             \exists z\in\Z^j,\qquad f_C(e,m,o,z)=0
\]
for a fixed integral polynomial. Signs and four squares convert
between integers and nonnegative variables. In particular the
equations do not need an exponentiation gate. The power of primes
in the specification belongs to a relation on integers that
was represented once, before choosing the pencil.

Both main systems impose \eqref{eq:aux1}. Use \eqref{eq:aux3} with $N=e$ for the following two tests on a scalar $v$.

\begin{equation}
\begin{array}{ll}
 l^2-e m^2+b n^2,& H(v)=1+64 b e^3 v^2,\\
 l^2+m^2+n^2,& H(v)=1+7v^4.
\end{array}
\label{eq:aux4}
\end{equation}

In the first line $b$ is the recovered Pell coordinate. At odd $p\in S$ it has valuation one. If $v$ has negative valuation, the target has odd valuation with leading unit the leading unit of $b$ times a nonsquare. The binary part of the form has even valuation when nonzero, so an odd valuation on the left requires the leading unit of $b$ times a square. Thus the first test forces integrality at those primes. The second forces integrality at two. Otherwise dividing by $v^4$ gives a sum of three rational squares equal to seven modulo eight. A minimal power-of-two denominator would give a sum divisible by four with some odd term, impossible, and three integral squares cannot give seven modulo eight.

Both tests admit integral witnesses for integral $v$ and also for $v$ with denominator an odd prime $t\notin S$. For the first form the target is a unit square at primes dividing $2eb$. Indeed if $t$ divides $e$ or $b$, the exponent three on $e$ or the valuation at least three of $b$ suffices. At all other primes the form is isotropic by the finite-field argument above, so represents everything by a hyperbolic plane. For the second form only two needs checking. For $v$ even at two the target is a square there. For $v$ odd at two it is eight modulo sixteen. Every $2$-adic integer of valuation one is a sum of three squares by subtracting one or one and four to leave a unit square, and multiplication by four covers valuation three. Real solvability is immediate. Hasse--Minkowski~\cite{Serre} gives rational representation in each case. For the indefinite form, if the homogenized solution has last coordinate zero then the form itself is isotropic, which also suffices.

Use the disjunction of these clauses.

\begin{enumerate}
\item Impose $f_C(e,m,o,z)=0$ and $my=1$. Test $m,o$ and every coordinate of $z$ by both lines of \eqref{eq:aux4}.
\item Impose $2\sum_{i=1}^4 v_i^2+3\sum_{i=5}^8 v_i^2=1$ and test each $v_i$ by both lines.
\item Impose $2y=1$ and $16v=e-14$, testing $v$ by the second line only.
\end{enumerate}

Use zero-one selectors summing to one, multiplying residuals by the active selector and forcing inactive variables to zero. Over $D_U$ for $U\subseteq S$, the first clause requires integral $m,o,z$, and an accepted product is invertible exactly when $V\subseteq U$. This gives the output set $\{o:(x,o)\in\mathcal C_U\}$ by monotonicity. Use disjoint unknown lists for the three clauses, in particular for their respective variables denoted by $y$. The second clause has no integral solution. The third fails either because two is not inverted or because $e\equiv6\bmod16$ and $v$ cannot be integral at two.

For an odd prime $t$ outside $S$ use the second clause over $D_{\{t\}}$. Write $(t^2-3)/2$ as four squares, set the next four coordinates to $(1,0,0,0)$ and divide all eight by $t$. For two outside $S$ use the third clause with integral $v$. In these positive instances always take the intended integral pair in \eqref{eq:aux1}.

\subsection{Making one prime control every rational solution}

For the first system, apply an additional test \eqref{eq:aux3} to \textbf{every} main unknown $v$, including selectors and all witnesses introduced so far. Keep these additional tests active throughout the entire main alternative, even for an unknown set to zero by an inactive inner clause. Use $N=e$ and

\begin{equation}
F=l^2+m^2+en^2,\qquad H(v)=1+64e(8e-1)v^2.
\label{eq:aux5}
\end{equation}

Every rational solution has $v$ integral at $q$. Otherwise the target has odd valuation and leading unit that of $e$ times a nonsquare, whereas the form after division by $d^2$ could have odd valuation only with leading unit that of $e$ times a square. Here $-1$ is nonsquare at $q$. Once $v$ is integral there, \eqref{eq:aux2} and the same minimum valuation argument show that every auxiliary coordinate is integral at $q$ as well.

Conversely \eqref{eq:aux5} admits integral auxiliary coordinates for \textbf{any} rational $v$ integral at $q$. There the target is a unit square. At all other odd factors of $e$, $-1$ is a square so the form is isotropic. At two, $-e$ is a sum of two squares since $-e/2$ is one or five modulo eight, hence a square or four plus a square, and two is itself a sum of two squares. Elsewhere use isotropy as before. Positivity, Hasse--Minkowski~\cite{Serre} and \eqref{eq:aux2} give the assertion. Thus all intended positive instances still lift for $U\subseteq S$ and for $U=\{t\}$ with $t\notin S$, $t\ne q$.

Each system has three alternatives, its main part and either of two extra choices $m_j d=1$ for $j=1,2$, with a fresh common variable $d$, distinct from the witnesses in \eqref{eq:aux2}, set to zero in the main part. The first system also has three free variables $v_0,v_1,v_2$ on either extra choice, each with a test \eqref{eq:aux5}. They and their test witnesses are set to zero in the main part. Call these three variables tags. Use three idempotent activation flags with pairwise products zero and sum one. Force inactive coordinates to zero and impose equations only on the active alternative.

In the second system use the main part without \eqref{eq:aux5} and no scaling anywhere. In the first system store \textbf{every} unknown, including activation flags, tags and final witnesses, multiplied by $e$. For the main unknowns, including their tests but excluding the three outer flags, also store $Y=ev^4$ for each $X=ev$ by imposing $e^3Y=X^4$. These fourth-power equations are not used for tags or their witnesses. Substitute all divided variables and clear denominators before making gates.

Over a subring of the rationals we can read the alternatives over the fraction field. The actual activation flags are zero or one. In the main alternative the fourth-power equations force each recovered main unknown to lie in the subring, since $e$ is squarefree. For $U\subseteq S$ neither additional choice can occur even with scaling, because $e/m_j$ is unavailable. Over every local ring one $m_j$ is a unit, so the corresponding choice with tags zero and integral witnesses gives both solutions by base change from $\mathbb Z[1/m_j]$.

On every rational solution of the first system, \textbf{all stored coordinates vanish modulo the same prime $q$}, by \eqref{eq:aux5}, the zero rules and $(m_j,q)=1$. All computed wires therefore have identical residues across these solutions. The freedom to choose the tags integral only at $q$ will permit a determinant supported on $q$ alone.

\subsection{Circuit}

Use a selector wire $j$ with value zero for system $A$ and one for $B$. Impose $j^2=j$. Multiply residuals by $1-j$ and $j$ respectively and force all inactive unknowns to zero. Use an input wire $\iota=e$ and a literal wire $v$ fixed by fresh wires $z,w$ through

\begin{equation*}
v-1+zw=0,\qquad w=0,\qquad zv=0.
\end{equation*}

Thus $v=1,z=w=0$. Use only addition, subtraction, multiplication and zero tests. The input enters only via $\iota v$ and the only bare constant is the displayed one. The only uses of the special wires $z,w$ are in these three equations. In particular, no path of copies is attached to either one. These identities over the rationals hold for the constructed solutions over each localization and persist under base change.

Define three distinguished wires $Z,H_1,H_2$ in each system. In the first they are the stored tags $ev_0,ev_1,ev_2$. In the second they are $d$ and the activation flags of the two additional choices. Put $R_0=e/q$. Index the two extra choices here by $\lambda=1,2$ independently of the system selector. The following formulas specify rational points of the first system.

\begin{equation*}
d=1/m_\lambda,\qquad v_0=1/(R_0m_\lambda),\qquad
v_k=\mathbf1_{k=\lambda}/R_0\quad(k=1,2).
\end{equation*}

Choose integral witnesses of \eqref{eq:aux5}, possible since these tags are integral at $q$. At either point the only potentially nonintegral \textbf{stored} inputs are $ed$ and $Z$, both with denominator dividing $m_\lambda$. In the corresponding second-system point only $d$ may have such a denominator.

Choose a fixed $K\ge2$ bounding the total formal degree of every computed wire in the three inputs first-system $ed,Z$ and second-system $d$, all other inputs treated as coefficients. Adjoin powers through $Z^K$ by successive multiplication in each system and include fresh terminal copies $i,l,l'$ per system of

\begin{equation*}
Z^K,\qquad Z^K H_1,\qquad Z^K H_2
\end{equation*}

respectively. These copies have no further uses. Assign fresh copies to gate arguments as needed, tying copies by equalities along paths. Thus products have distinct inputs and no ordered product repeats. Linear terms within a gate involve distinct wires. Keep the special equations for $v,z,w$ unchanged and use the original input wire in $\iota v$. These operations preserve the degree bound and agreement of residues. In either specified point every wire becomes integral on multiplication by $m_\lambda^K$.

\subsection{A power readout for denominators}\label{sec:readout}

We add one chain of unused outputs to the first system. Its only
purpose is to make a denominator calculation exact. Denote the
variable in $my=1$ of the first clause by $y$. Write
\[
                 X_y=ey,\qquad Y_y=ey^4
\]
for the two stored coordinates. Take $L$ strictly larger than one
and than every total formal degree of a wire in these two stored
coordinates, treating the other stored coordinates and $e$ as
coefficients. Append successive powers of $Y_y$ through $Y_y^L$.
Use fresh copies as before. The new powers have degree zero in
the stored tag variables and extra-choice denominators used to
define $K$. At the two extra choices $Y_y=0$. All the residue
and denominator assertions at those choices therefore persist.

These degree conventions are syntactic. When the inputs to a
gate have respective bounds $i,j$, use their maximum at a linear
gate and their sum at a product gate. Copying a wire preserves
its degree. The circuits are fixed finite lists, so $K,L$ are
absolute constants, however large a program may be encoded by $e$.

\chap{A matrix space with two pivots}\label{s:2}

We now start the linear algebra construction. In this section
letters naming rows, columns and slack pairs are formal indices.
In particular $a,b$ denote two new rows distinct from the wires
that encode the Pell solution. A wire indexed by $j$ will mean
the selector of the two systems. Matrix labels are kept distinct
even when their assigned numerical values coincide.

\subsection{Homogenization and slack variables}

Use ordinary row and column indices consisting of the wires and an extra index $u$. Use the following linear forms $F_h$ on this block.

\begin{itemize}
\item Include $M_{qu}-M_{uq}$ for every wire $q$.
\item Translate circuit equations by replacing a product $q q'$ by $M_{qq'}$, a linear term $q$ by $M_{qu}$, and the literal constant in the special equation by $M_{uu}$.
\end{itemize}

All coefficients are $0,\pm1$. For instance a gate $w=xy$ gives
\[
                  M_{xy}-M_{wu}=0
\]
on a product for which $u$ is normalized on both sides.
The literal gate gives $M_{vu}-M_{uu}+M_{zw}=0$. We cannot
simply impose these equations on the entire slice space. That
would make it difficult to give a simple integral basis of the
kernel. Instead we reserve two diagonal entries per equation.
On normalized products both entries vanish. Away from the
pivot rows they can absorb arbitrary values of a form.

Adjoin a pair of slack indices $h+,h-$ on both sides per form. Add two rows $a,b$ and one column $0$. Write $\alpha=M_{a0},\ \beta=M_{b0}$. Impose

\begin{equation*}
\begin{aligned}
M_{u0}&=\alpha+\beta,& M_{\iota0}&=e(\alpha+\beta),\\
M_{au}&=\alpha,&M_{bu}&=\beta,\\
M_{aj}&=0,&M_{bj}&=\beta,\\
M_{s0}&=M_{as}=M_{bs}=0 &&(s\text{ slack}),\\
M_{h+,h+}-M_{h-,h-}&=F_h(M).
\end{aligned}
\end{equation*}

Call this rectangle the core. For each core row $q\ne b$ add a private column $\bar q$ supported only at $q$. For each core column $q\ne0$ add a private row $\bar q$ supported only at $q$. All these allowed positions are independent. Finally add one isolated row and column with just their intersection allowed, freely. Call this extra index $\star$. The resulting matrices are square of size $n$ equal to the sum of the two core dimensions. Call their module $W$.

\subsection{The count of basis elements}

Write $d_0$ for the number of ordinary indices, including $u$,
and $f$ for the number of forms. If $t=d_0+2f$, the rectangle
has $t+2$ rows and $t+1$ columns. We add $t+1$ private
columns and $t$ private rows and the isolated pair, so
\[
                        n=2t+3.
\]
Its dimensions and all index labels are independent of $e$.
The positions supporting the private columns are different
from all positions supporting the private rows. These $2t+1$
units together with the isolated unit form $n-1$ pairs with
distinct row and column labels. The missing labels are the
row $b$ and column zero.

For reference, the numbers of free entries in the three
border lines of the core after excluding the pivots are as
follows. In each of the two pivot rows exclude column zero,
$u,j$ and all the slack columns. In column zero exclude the
pivot rows, $u,\iota$ and all the slack rows. This leaves
$d_0-2$ free entries in each line. The remaining square of
size $t$ has one independent relation per slack pair, since
each such relation contains a separate diagonal coordinate
with coefficient one. The total is
\[
             r=2+(n-1)+3(d_0-2)+t^2-f.
\]
In particular $r>n$ since $t=d_0+2f$ and the circuit includes
several wires.

\subsection{An integral basis and its reading operations}

With $e_i$ denoting coordinate vectors on the appropriate side, put

\begin{equation*}
D_a=e_a(e_0+e_u)^t+(e_u+e\,e_\iota)e_0^t,\qquad
D_b=e_b(e_0+e_u+e_j)^t+(e_u+e\,e_\iota)e_0^t.
\end{equation*}

They give the two pivot directions. The kernel of both pivots has the following simple basis.

\begin{enumerate}
\item Use the isolated unit, the private units and every free unit in rows $a,b$ or column $0$.
\item Away from these rows and column in the core use every unit involving slack except the slack diagonal. For each pair add the outer square of $e_{h+}+e_{h-}$.
\item For ordinary indices $q,q'$ use $(e_q+p)(e_{q'}+p)^t$, where $p$ sums the slack vectors $e_{h+}$ or $e_{h-}$ matching the positive or negative occurrences of $M_{qq'}$ in the forms.
\end{enumerate}

These products satisfy the equations. Eliminate the pivots, then the ordinary block, then equal residual slack diagonals and finally the free units. This gives unique coefficients by integral linear operations on the entries, hence a split basis after every base change. Let $r$ be its length including the pivots.

Use these matrices as third slices, replacing $D_b$ by $D_b-D_a$ and then applying the row change $e_b\mapsto e_b+e_a$, fixing other vectors. The difference becomes $e_b(e_0+e_u)^t+(e_a+e_b)e_j^t$. All fixed simple slices remain binary, since those involving row $b$ are units. Only $D_a$ contains $e$, in one position. Both changes are unimodular and we undo them for the proof. Private and isolated units give all row directions except $b$ and all column directions except $0$. The slice $D_b$ supplies the missing directions by projection and subtraction, proving splitness in the other modes.

We make explicit why the splitting assertions do not require a
left inverse depending on the parameter. Read the two coefficients
$\alpha,\beta$, the entries of the ordinary block and the entries
of the free positions before any use of $e$. Subtracting the
two pivot matrices affects positions in column zero, with the
entry involving $e$ only at $(\iota,0)$, and the prescribed
positions of the two pivot rows. None of these is read for the
other coordinates. The ordinary products have fixed coefficients.
After removing them, the two diagonal entries of each slack pair
agree. Read one of them and subtract the corresponding outer
square. The final free entries, including the off-diagonal
slack entries removed in these operations, have coefficients
given by fixed integer linear forms in the original entries.
These instructions define a linear map on the entire ambient
matrix module and are a left inverse on the listed columns.

For the first flattening use the private columns and the isolated
unit to read all but row $b$. Column $u$ of $D_b$ is $e_b$
and supplies the remaining functional. For the second flattening
use the private rows and isolated unit, then use the row $b$ of
$D_b$ and subtract the already available $u$ and $j$ coordinates.
These operations are independent of $e$. Conjugating the
instructions by the two fixed unimodular transformations gives
the required left inverses for the actual binary pencil.

\begin{example}[A signed pair of occurrences]
Suppose a cell $(k,l)$ occurs positively in one form $F_1$ and
negatively in another $F_2$ and nowhere else. Its basis column
in the construction is the product
\[
 (e_k+e_{1+}+e_{2-})(e_l+e_{1+}+e_{2-})^{\mathsf T}.
\]
Its two marked diagonal entries contribute the required $+1$
and $-1$ to the two differences. The other new entries are free
slack positions. No entry of this product has to be negative.
When eliminating this column from a general matrix those extra
entries are precisely why the free slack coordinates must be
read last.
\end{example}

\chap{Normalized products}\label{s:3}

Over the rationals let $xy^t\in W$ have $\alpha\ne0$. Normalize the vectors by $x_a=y_0=1$, dividing the product by its pivot. Then $y_u=1,y_j=0$, so $M_{bj}=\beta$ forces $x_b=0$. Hence $x_u=1,x_\iota=e$. All slack components vanish by the zero conditions. The isolated components vanish by support. Private rows vanish since column zero is nonzero. Private columns vanish since the left vector has at least two nonzero core coordinates. The ties now identify the wire values on both sides and the circuit enforces the first system.

For $\beta\ne0$ normalize $x_b=y_0=1$. Now $y_u=y_j=1$, forcing $x_a=0$. The same equations give the second system. Conversely either system produces the corresponding normalized product by these formulas, also over any ring. For $U\subseteq S$ a normalized product of the respective type over $D_U$ therefore exists exactly when $x\in A_U$ or $x\in B_U$, respectively, with $x$ now denoting the encoded input.

For either normalized pair, keeping one vector fixed forces the other up to scalar. Indeed if $hy^t\in W$, the equations at $j$ eliminate the opposite pivot row. Column zero fixes the unit and slack entries and kills the private and isolated rows. The ties fix the wires as multiples of the given ones. For $xk^t\in W$ the occupied pivot row fixes $k_u=k_0$ and kills the slack entries, the private and isolated columns vanish by support, and the ties give the result.

\subsection{From one-sided rigidity to grouped matrices}

We spell out the argument separately because an arbitrary vector
in an enlarged mode may itself have high matrix rank when the
mode is ungrouped. Let $f,g$ be rational vectors with blocks
indexed by the first and second indices of the constructed
tensor. Suppose every evaluation at a fixed pair of auxiliary
indices belongs to $W$. This means that, writing
\[
      f^{(h)}=(f_i(h))_i,\qquad g^{(k)}=(g_i(k))_i,
\]
one has $f^{(h)}(g^{(k)})^{\mathsf T}\in W$ for all $h,k$.
This holds in particular in a product of slice spaces.

Suppose that the block $f_a g_0^{\mathsf T}$ is nonzero. Choose
$h_0,k_0$ at which its entry is nonzero, and put
\[
       x=f^{(h_0)}/f_a(h_0),\qquad
       y=g^{(k_0)}/g_0(k_0).
\]
For arbitrary $h$ the evaluation at $(h,k_0)$ implies
$f^{(h)}y^{\mathsf T}\in W$. The one-sided calculation forces
$f^{(h)}=f_a(h)x$, including the case of zero pivot coordinate.
In the other direction evaluating at $(h_0,k)$ forces
$g^{(k)}=g_0(k)y$. Consequently
\[
   fg^{\mathsf T}=(xy^{\mathsf T})\otimes(f_a g_0^{\mathsf T}).
\]
Exactly the same assertion holds for row $b$ when its block is
nonzero. The argument only uses linear equations after making
the initial normalization. In particular it applies even when
some other blocks vanish identically.

The use of two nonzero core rows of the normalized first vector
is essential in the statement that its private columns vanish.
A single core row can support an arbitrary private coordinate.
Such simple matrices really do occur in the kernel, and they will
supply the coordinate restriction just below full subrank.

\chap{Completing two columns by one simple matrix}\label{s:4}

Rank is the minimum length of a list of simple matrices whose span over the coefficient ring contains all slices. The third factors give exactly the required coefficients. For a split list of $r$ slices, attainment at $r$ is equivalent to a simple basis of the slice module. Indeed write the flattening as $LY$, where $L$ lists the simple matrices and $Y$ is square. A left inverse of the flattening gives a left inverse of $Y$, so $Y$ is invertible by determinants. The lower bound follows by passage to a residue field.

Consider either system, with its pivot $\alpha$ or $\beta$, and put $s=q$ for the first and $s=1$ for the second. Set aside the corresponding $D_a$ or $D_b$ and the two units $E_{il},E_{il'}$ from that system's terminal copies. The units occur since the terminal copies participate in no products with each other. The three vacated coefficients are read by the pivot and $M_{il},M_{il'}$.

Take the two normalized solutions at the named choices $d=1/m_j$ for $j=1,2$. The distinguished values are $Z=s/m_j$ and $H_k=s\mathbf1_{k=j}$. Multiplying each normalized vector by $m_j^K$ gives integral vectors by the degree bound. The two resulting outer products have vacated coefficient columns

\begin{equation*}
\begin{pmatrix}
m_1^{2K}& m_2^{2K}\\
s^{2K+1}&0\\
0&s^{2K+1}
\end{pmatrix}.
\end{equation*}

These products belong to the integral slice module since its defining equations hold over the rationals and have integer coefficients. The two minors involving the first row have gcd $s^{2K+1}$. By B\'ezout append $(0,h,h')^t$ to make this the determinant. The corresponding matrix $hE_{il}+h'E_{il'}$ is simple because the units share a row.

For the second system this gives an integral simple basis of $\ker(\alpha|_W)$, retaining all other pivot-zero generators. Thus splitting $D_a$ into two terms always gives rank at most $r+1$. A normalized first solution gives rank $r$ by adjoining its product instead. This proves rank optimality when any prime outside $S$ other than $q$ is inverted. If $q$ is inverted the determinant $q^{2K+1}$ from the first system is itself a unit. Apply both completions at once, with disjoint sets of three vacated coordinates. Their off-diagonal blocks vanish because the opposite system is inactive and its terminal values are zero. This proves optimality also in the last case.

Over a local ring both normalized solutions exist by Section~\ref{s:1} and can directly replace $D_a,D_b$. This also works over finite commutative rings by their decomposition into local factors.

\subsection{The determinant and its support}

Here is the determinant argument with the divisibility
conditions separated. Write $A=m_1^{2K}, B=m_2^{2K}$ and
$C=s^{2K+1}$. With the appended column it reads
\[
           \det\begin{pmatrix}A&B&0\\ C&0&h\\ 0&C&h'\end{pmatrix}
                    =-C(Ah+Bh').
\]
Choose $Ah+Bh'=-1$ using $\gcd(m_1,m_2)=1$. No inverse of
either denominator is required in the final list of products.
The coefficients below or above the displayed block in the
remaining kernel coordinates are irrelevant, since all those
other columns are retained as coordinate basis elements.
In particular in the first system the determinant can be
chosen to be a power of $q$ even if each individual rational
point uses several unrelated denominator primes.

The two rows labelled by $E_{il}$ and $E_{il'}$ in this
coefficient calculation come from \emph{terminal} wires.
Although the terminal equalities mention the copies as
linear variables, no ordinary product containing both of the
terminal wire labels occurs in the circuit. Thus neither
of these two cells produces any slack correction. Both unit
matrices genuinely belong to the kernel. This is why the
B\'ezout combination with a common left vector is available.

\chap{The first pivot under arbitrary split products}\label{s:5}

Take any $D=D_U$ and let the split third slices of $Z$ span $V$. A decomposition at length $rc$ gives a split simple basis of $W\otimes V$. Every basis product nonzero in the isolated $(\star,\star)$ block must be supported entirely on that block by the forbidden cross entries, working over the fraction field. The nonzero projections therefore give a simple basis of $V$, forcing $R(Z)=c$.

It remains to prove necessity of $x\in A_U$ when $U\subseteq S$. Write a basis product $fg^t$ in blocks. Whenever $H=f_a g_0^t$ is nonzero, fix auxiliary row and column indices giving a nonzero entry there. The corresponding evaluation belongs to $W$ and normalizes over the rationals to a first-system product $xy^t$. Varying just the auxiliary row and then just the auxiliary column, Section~\ref{s:3} gives $f_i=x_i f_a,\ g_j=y_j g_0$. Thus the whole product is $xy^t\otimes H$.

Modulo $q$ all basis products having nonzero $H$ belong to one fixed line tensored with the reduction of $V$, by Section~\ref{s:1}. Hence at most $c$ have nonzero $H$ before reduction, since the entire basis is split. Projection onto that block surjects onto $V$, so exactly $c$ occur and the blocks form a basis of $V$. Each block is primitive by splitness, meaning its entries generate $D$. As the product has entries in $D$, taking a B\'ezout combination shows that $xy^t$ has entries in $D$ as well. This gives a normalized solution over $D$, forcing acceptance by the first system. Taking $Z$ to be a scalar unit proves the one-copy necessity, and tensoring witnesses proves sufficiency in the product law. For $U\not\subseteq S$ the first program condition is automatic by convention and the preceding section supplied the required one-copy decomposition. The isolated-block argument works unchanged over these rings.

\textbf{Why splitness matters.} Take an encoded failure of $A_\varnothing$ over the integers. The scalar auxiliary $[m_1^{2K}]$ has rank one. Nevertheless $m_1^{2K}T$ has rank $r$. Use the simple basis of $\ker\alpha$ from Section~\ref{s:4} and just the first cleared first-system product, with pivot $m_1^{2K}$. They span the scaled slices since subtraction of this product from $m_1^{2K}D_a$ leaves an integral element of that kernel. Rational flattening gives the matching lower bound. Thus even independent auxiliary slices of optimal rank can erase a failure when the inclusion does not split.

\chap{The second pivot in every full restriction}\label{s:6}

Full subrank of a tensor with square slices of side $N$ means the slice module contains $N$ products $f_tg_t^t$ with the two lists of vectors unimodular bases. Indeed if the first two restriction maps are $L,R$ and the selected slice combinations are $H_t$, then $LH_tR^t=E_{tt}$. Sum and take determinants to get invertibility, then undo the maps. Conversely use the inverse basis matrices and the indicated slice combinations.

The private and isolated slices together give a coordinate restriction to $\Delta_{n-1}$. A normalized second-system solution gives the missing term, since its two vectors have unit entries precisely where needed to complete both coordinate bases. Thus $x\in B_U$ suffices for full subrank over $D=D_U$, and the same construction always works locally, over finite rings and over all $D_U$ with $U\not\subseteq S$.

For necessity take \textbf{any} auxiliary $Z$ of format $m\times m\times c$, with $m\ge1$, and suppose the product has subrank $nm$. Use the two bases above, again suppressing the column label and writing vectors in blocks. Every auxiliary row and column evaluation belongs to $W$.

For each private row the corresponding $m$ rows of the left basis matrix are independent over the rationals. Pick $m$ columns with independent blocks there. In each such column the right vector can only be supported at the unique core column paired to this private row. Likewise each private column forces $m$ choices with left vector supported at its paired core row. These classes are disjoint. Two distinct private rows would force incompatible right supports, and a private row and a private column cannot both occur in the same pair since their intersection is forbidden. The analogous assertion holds for two private columns.

The isolated left block similarly forces $m$ further choices with both vectors supported on the isolated blocks. Their right and left vectors exhaust both isolated spaces over the rationals, and no other position can have an isolated component. The two isolated diagonal blocks are unimodular by taking determinants. Delete these choices and the isolated rows from the two basis matrices.

There are now $(n-2)m$ chosen positions. The private column choices span exactly the left core rows other than $b$, while the private row choices are the only positions with a nonzero left private block. Indeed all the right directions on each forced core column are already exhausted by its $m$ independent basis columns. Thus any further left private block would force dependence. The same argument applies with the sides exchanged.

Order the left rows by private blocks, then $b$, then the remaining core rows. Order its columns by private row choices, then the $m$ unchosen positions, then private column choices. This matrix is block lower triangular. The analogous right ordering exchanges private rows and columns and uses $0$ in place of $b$. Consequently on the unchosen positions both the left $b$ blocks and the right $0$ blocks form unimodular bases of $D^m$.

In each of these positions fix auxiliary row and column indices at which the $(b,0)$ block has nonzero entry. This evaluation belongs to $W$ and normalizes to a second-type product over the rationals. Varying first the auxiliary row alone and then the column alone, the rigidity statement in Section~\ref{s:3} makes the corresponding vectors proportional to those normalized vectors, with scalars given by the entries in blocks $b,0$. The product factors as a normalized second-type matrix times $f_b g_0^t$. The latter matrix is primitive since both vectors are basis columns, forcing a normalized solution over $D$. Hence $x\in B_U$. Also the $m$ blocks $f_b g_0^t$ belong to the slice module of $Z$ and certify $Q(Z)=m$.

Taking the scalar unit as auxiliary proves necessity for one copy. Tensoring positive witnesses gives sufficiency in the subrank product law.

\subsection{A determinant check on the two bases}

Denote the numbers of private rows and columns by $a_0$ and
$b_0$, so that $a_0+b_0=n-2$. After removing the isolated
choices, let $\mathcal R$ be the private row choices,
$\mathcal C$ the private column choices and $\mathcal M$ the
remaining choices. Their sizes are $a_0m,b_0m,m$.
In the left matrix use this order of column groups,
$\mathcal R,\mathcal M,\mathcal C$. In the right matrix use
$\mathcal C,\mathcal M,\mathcal R$. The two arrays have the forms
\[
 \begin{pmatrix}
 L_1&0&0\\ *&L_2&0\\ *&*&L_3
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 R_1&0&0\\ *&R_2&0\\ *&*&R_3
 \end{pmatrix}.
\]
The diagonal sizes on the left are $a_0m,m,b_0m$ and on the
right $b_0m,m,a_0m$. The upper right zeros follow from forced
support. The upper middle zeros follow from exhaustion of the
opposite core spaces. The middle right zeros follow from the
omitted labels $b,0$. Determinants are units, so each middle
block is invertible over the original coefficient ring. In
particular both block columns in each remaining product are
primitive there. This is the step that converts rational
one-sided rigidity into a conclusion over the coefficient ring.

\subsection{Conclusion of the two tests}

The one-dimensional auxiliary tensors with entry one give the
necessity statements at one copy. The $r+1$ construction and
the $n-1$ coordinate restriction bound the two possible losses
on failure. For the local assertions, a homomorphism from
$\Z[1/m_j]$ exists whenever $m_j$ maps to a unit. In a local
ring at least one of the two coprime integers has this property.
A finite commutative ring is a finite product of local rings.
One may see this by taking powers of its finitely many maximal
ideals and applying the Chinese remainder theorem, since the
intersection of the maximal ideals is nilpotent. For the latter
fact the descending powers stabilize by finiteness and Nakayama's
lemma annihilates the stable power. Over the product ring,
certificate coordinates can be chosen componentwise, with the
same lengths and sizes in each component.

This proves Theorem~\ref{thm:main}. The product statement follows
by the two necessity proofs and the tensor product of positive
witnesses. For a list of encoded factors the third flattening
of every subproduct is split by the tensor product of the
individual left inverses, with the evident row permutations.
Applying the product statements inductively proves
Theorem~\ref{thm:prod}.

\chap{The two exponential rates}\label{s:7}

The following constructions are integral, so apply after extension to every coefficient ring in the theorem. For rank, keep the fixed simple basis of $\ker\alpha$ from Section~\ref{s:4}. With a formal variable $s$ set

\begin{equation*}
X=e_z+s(e_a+e_u+e\,e_\iota)+s^2e_w,\qquad
Y=e_z+s(e_0+e_u+e\,e_\iota)+s^2e_w.
\end{equation*}

In $XY^t=\sum_{i=0}^4 s^i H_i$ the matrices $H_0,H_1,H_2-D_a$ belong to $\ker\alpha$ inside $W$. Indeed the ordinary coordinates agree, the selector is zero, $zw$ cancels the constant through degree two, the zero test on $w$ begins at degree three, and the only use of $\iota$ multiplies by the vanishing literal wire. The remaining pivot constraints follow immediately.

In the basis presentation multiply the fixed simple slices by $s^2$ and replace $D_a$ by

\begin{equation*}
XY^t-H_0-sH_1-s^2(H_2-D_a).
\end{equation*}

The corrections can be absorbed in the third factors of the fixed terms. Thus $r$ polynomial simple tensors have sum beginning with $s^2 T(e)$ up to an invertible change of slice basis. Extracting degree $2k$ in the grouped power distributes the degree among three vector factors, giving

\begin{equation*}
r^k\le R(T(e)^{\otimes k})\le \binom{2k+2}{2}r^k.
\end{equation*}

For subrank take the private and isolated units and $D_b$, permuting to put these units and the pivot $(b,0)$ on the diagonal. The remaining entries in $D_b$ change at least one of its two distinguished coordinates to a different one. In the power retain in all three modes words with exactly $h$ distinguished coordinates. Every term containing a changed entry disappears since it has strictly fewer distinguished coordinates on at least one side than on the slice label. Thus

\begin{equation*}
n^k\ge Q(T(e)^{\otimes k})\ge
\max_h\binom{k}{h}(n-1)^{k-h}\ge n^k/(k+1).
\end{equation*}

Taking roots gives both limits. Thus even simultaneous knowledge of both rates and every local answer leaves the full range of monotone computably enumerable choices on the prescribed finite lattice.

\subsection{Checking the lowest coefficients}

We give a direct account of which equations are used in the
formal expansion. Write $H=XY^{\mathsf T}$ and calculate modulo
$s^3$. Then $H_{a0}=s^2$, $H_{b0}=0$ and $H_{u0}=H_{au}=s^2$.
The required input coordinate is $H_{\iota0}=es^2$. The
selector coordinate is zero. The ties hold since both ordinary
vectors have the same ordinary coordinates and their $u$
coordinates agree. All slack coordinates vanish. For the three
literal equations the values of the corresponding forms are
\[
 H_{vu}-H_{uu}+H_{zw}=0,\qquad
 H_{wu}=s^3,\qquad H_{zv}=0.
\]
The input wire is only used in $H_{\iota v}=0$. Every other
equation uses zero wire entries in this expansion, including
the copies needed for the circuit. Thus all slack differences
vanish through degree two, as do the required forms. This
checks the three kernel claims one coefficient at a time.

The degree argument only needs the corrections through degree
two. It would be incorrect to substitute $s=1$ in the displayed
polynomial identity and infer an exact simple basis for $T$.
Indeed the degree-three term in the zero test on $w$ already
shows why the polynomial product does not usually belong to
the slice space at that value.

For the word calculation one can also see the surviving
diagonal directly at $k=2$. A distinguished letter in position
one followed by a private or isolated letter contributes one of $n-1$
products with just that distinguished position. The reverse
order contributes $n-1$ others. Replacing the distinguished
entry by any other entry of $D_b$ loses the distinguished
position in at least one of the first two modes, with no place
where the count can be restored. Hence all $2(n-1)$ entries
survive with no cross terms. The same monotone count works
for every word length and does not demand an ordering of the
other $n-1$ letters.

\chap{Uniform estimates for finite products}\label{sec:finite}

The degree argument and the restriction by words in
Section~\ref{s:7} work unchanged for nonidentical factors from
the pencil. In the rank argument take one polynomial expansion
for each input, all with the same formal parameter. The lowest
degree in the product is $2k$ and the only contribution at that
degree uses the term of degree two in each copy. Every grouped
simple polynomial term is
\[
         U(s)\otimes V(s)\otimes W(s).
\]
Its coefficient of degree $2k$ is a sum of at most
$\binom{2k+2}{2}$ simple tensors by writing $i+j+l=2k$ with
nonnegative indices and taking the coefficient vectors.
In the subrank argument the positions of the pivot and the
private units are independent of the input. All unwanted entries
move in the same direction in the word count. This proves
Theorem~\ref{thm:rate} also for mixed lists.

We record stronger uniform bounds, obtained without formal
parameters. They make use of the existence of decompositions
and restrictions over two coefficient rings. In particular
they apply also to the variant in Section~\ref{sec:alternative}.

\subsection{A two-denominator argument}

\begin{lemma}[Patching restrictions]\label{lem:twoterm}
Let $H$ be any integral tensor. Let $a,b$ be coprime positive
integers. Suppose that over each of $\Z[1/a]$ and $\Z[1/b]$
the rank of $H$ is at most $r_0$ and its subrank at least $n_0$.
Then
\[
 R_\Z(H)\le 2r_0,\qquad
 Q_\Z(\Delta_2\boxtimes H)\ge n_0 .
\]
Either conclusion needs only the corresponding hypotheses.
\end{lemma}
\begin{proof}
Choose powers $A=a^i$, $B=b^j$ clearing the denominators in
the respective certificates, multiplying the individual vectors
or maps by suitable powers. We can take the same multiplier on
every summand of a rank certificate by increasing a power in
its third vector. We obtain decompositions of $AH,BH$ and,
after increasing powers if needed, restrictions of $H$ to
$A\Delta_{n_0},B\Delta_{n_0}$.

Choose integers $u,v$ with $uA+vB=1$. In the rank case take
the two lists of terms scaled by $u,v$ and concatenate them.
In the subrank case use that $\Delta_2\boxtimes H$ has two
disjoint copies of $H$. On the first copy use the restriction
producing $A\Delta_{n_0}$ with its third map multiplied by
$u$. On the second copy use the other restriction, scaling
the third map by $v$. Define each of the three maps by its
two blocks of columns. There are no mixed terms in the source
tensor. The output is exactly $\Delta_{n_0}$.
\end{proof}

\begin{corollary}\label{cor:constant}
For an arbitrary product $L_0$ of $k\ge1$ encoded inputs, over
any $D_U$ we have
\[
    R(L_0)\le 2r^k,\qquad
    Q(L_0)\ge \left\lfloor\frac{n-1}{2}\right\rfloor n^{k-1}.
\]
\end{corollary}
\begin{proof}
Choose two distinct primes outside the union of the finitely
many programming sets. Inverting either one gives equality for
every slot, hence the rank bound by Lemma~\ref{lem:twoterm}.
For the subrank bound, reserve the first slot, restricting it
to the diagonal of size $n-1$ given by its private and isolated
positions. Pair off those positions and apply the lemma on each
pair to the remaining product, with $n_0=n^{k-1}$. The output
copies are disjoint, so their sizes add. For $k=1$ just use
the original restriction. All these certificates are integral
and can be extended to $D_U$.
\end{proof}

A useful further saving in the rank estimate comes from sharing
columns that were integral before the two clearings. In fact
\[
 R_\Z(L_0)\le 2r^k-(r-1)^k .
\]
For each factor choose the two primes above also different from
all the designated $q$'s. Over each localization take the same
$r-1$ integral simple kernel matrices and adjoin a normalized
first solution. Use those lists to span the tensor product.
Both lists contain the same $(r-1)^k$ matrices from the kernel
slots. In clearing the decompositions keep these matrices
unscaled, clearing their coefficient vectors in the third mode
instead. After the B\'ezout sum merge the two coefficient vectors
at every common matrix. This gives the stated estimate. It leaves
open the possibility of a substantially smaller excess.

\subsection{Why patching a rank certificate differs from patching a restriction}

Scaling the entire tensor by a nonunit multiplier is dangerous
for subrank. If $a$ belongs to a maximal ideal of $D$, any
restriction of $aH$ reduces to zero over the residue field.
Since a nonempty diagonal cannot reduce to zero,
\[
                          Q_D(aH)=0 .
\]
This explains the auxiliary diagonal in Lemma~\ref{lem:twoterm}.
It is important that both maps act on disjoint copies of the
original tensor. One cannot first multiply the tensor by a
common denominator and then use a restriction at the desired
size.

There is a related obstruction even for a fixed size of auxiliary
diagonal. If $Q(T)<n$, Theorem~\ref{thm:prod} gives
\[
   Q(T\boxtimes\Delta_m)<nm
\]
for every $m\ge1$, although the lemma always allows one full
copy of size $n$ inside two copies. Thus the distinction between
full and partial recovery persists with arbitrarily many copies.

\subsection{Two certificates for the rank growth}

The polynomial dependence on $k$ in Theorem~\ref{thm:rate} is
weaker than the constant in Corollary~\ref{cor:constant}. Its
additional content is the following integral identity. For each
single input there exist $r$ triples of polynomial vectors such
that
\[
       \sum_{\ell=1}^r U_\ell(s)\otimes V_\ell(s)
                          \otimes W_\ell(s)
             = s^2 T + s^3 H(s).
\]
The coefficient tensors of $H$ have integral entries. One may
take all three lists of degree at most two in $s$ in the basis
presentation. Indeed for a kernel matrix $K_i$ with its fixed
simple factorization the third factor is
\[
 s^2 e_i -
  (c_{0i}+s c_{1i}+s^2 c_{2i}) e_*
\]
where the $c_{\nu i}$ express the three corrections of
Section~\ref{s:7} in the kernel basis. Here $e_*$ is the
coordinate vector for the remaining slice. Use $X,Y,e_*$ from
that section for the last triple. The inverse slice basis
change is integral. This verifies the identity without evaluating
the parameter at any nonunit.

The estimates therefore have different inputs. The two-denominator
proof uses positive solutions after scalar extension. The polynomial
identity uses the literal circuit equations even at a negative
instance. The latter calculation remains meaningful for a formal
parameter in every characteristic.

\subsection{Changing the coefficient ring}

We give some consequences over other commutative rings. In this
subsection a ring map preserves the identity. A map $A\to B$
carries rank certificates forward and carries restriction
certificates forward, so for any integral array $H$,
\[
                      R_B(H)\le R_A(H),\qquad
                      Q_B(H)\ge Q_A(H).
\]
In particular equality holds for both invariants if there are
maps in both directions. The integer coefficients are essential
here when the two maps need not be inverse. For a polynomial
algebra over $A$ or its localization obtained by making each
variable a unit, evaluation at one gives such a return map.
For a formal power series algebra the constant term gives one.

Let $\mathfrak c(A)$ be the set of positive characteristics of
the residue fields at the maximal ideals of $A$. A rational
prime $p$ is a unit of $A$ precisely when $p\notin\mathfrak c(A)$.
Indeed a nonunit lies in a maximal ideal, in whose residue
field a vanishing rational prime is the characteristic.

\begin{proposition}\label{prop:ring}
If the complement of $\mathfrak c(A)$ contains a prime outside
the programming set of $T$, then $R_A(T)=r$ and $Q_A(T)=n$.
If that complement is infinite, both bounds hold for every
encoded tensor and every finite grouped product at the
corresponding dimensions. In particular this applies to any
nonzero semilocal ring and to any nonzero ring of positive
characteristic.
\end{proposition}
\begin{proof}
For the indicated prime a map $\Z[1/p]\to A$ exists. Use the
positive certificates at that localization, and the split
flattening and dimension bounds over $A$. For a finite product
choose a prime outside the union of its programming sets.
A semilocal ring has only finitely many maximal ideals. If
the characteristic is a positive integer $m$ the only possible
positive residue characteristics divide $m$.
\end{proof}

There is also a statement about detecting failure by passage
to larger rings. Let $I$ be any nonempty index set and let
$A_i$ be nonzero commutative rings. For integral $H$,
\[
     R_{\prod_i A_i}(H)=\max_i R_{A_i}(H),\qquad
     Q_{\prod_i A_i}(H)=\min_i Q_{A_i}(H).
\]
The sets of possible values are finite for a given format.
Projection gives one inequality in each statement. For the
reverse inequalities take certificates in each component, pad
short decompositions by zero terms and truncate large diagonals
to the required size. Collect the entries of the corresponding
vectors or maps into elements of the product ring. These
finitely many elements solve the equations coordinatewise.

For example, the diagonal map
\[
                 \Z\longrightarrow\prod_p \Z_{(p)}
\]
is injective. The rank and subrank over its target attain both
bounds for every encoded input. Every prime occurs as a residue
characteristic, by projection and reduction in the corresponding
factor. Thus failure of the sufficient condition of
Proposition~\ref{prop:ring} does not settle either extremal test.
Over the source, all four pairs of answers at the bounds occur.
An independent family of local certificates can exist in a
single ring containing $\Z$ even though a global integral
certificate need not exist.

For a different example take a finite family of subsets $V_i$
of a prescribed $S$ and the ring $A=\prod_i D_{V_i}$. At $A$
the two questions give exactly the conjunctions of the respective
programs at the $V_i$. One may discard any $V_j$ containing a
different $V_i$, by monotonicity. Conversely two different
nonempty antichains of subsets give different conjunctions
for a suitable choice of programs. For if their generated upper
sets differ, use one of those upper sets as the success set.
Choose the one that fails to contain a generator of the other.
All elements of the chosen antichain then succeed and at least
one element of the other fails. The identity between an
antichain and the minimal elements of its upper set ensures that
one such choice is possible. Either program can exhibit the
distinction independently.

\subsection{Finite covers by coefficient localizations}

The construction of Lemma~\ref{lem:twoterm} has a ring version
which is sometimes useful even when the exact tests do not
descend. Let $A$ be any nonzero commutative ring, suppose
$f_1,\ldots,f_b$ generate its unit ideal and let $H$ be a
tensor over $A$. Assume that each nonzero $A[1/f_i]$ has
certificates of rank at most $r_0$ and subrank at least $n_0$
for $H$. Then
\[
 R_A(H)\le b r_0,\qquad
 Q_A(\Delta_b\boxtimes H)\ge n_0 .
\]
Here the scalars and certificates need only be defined on their
respective localizations.

For a proof, clear powers of $f_i$ in all the vectors and maps.
The resulting identities for $f_i^{N_i}H$ or for images
$f_i^{N_i}\Delta_{n_0}$ may at first hold only in $A[1/f_i]$.
Every coordinate of every discrepancy is annihilated in $A$
by a power of $f_i$. There are finitely many coordinates.
Increase the exponent by one common sufficiently large amount,
multiplying the third vectors or third map by the missing power.
The identities now hold in $A$. If a localization was zero,
some power of $f_i$ is zero and zero lists and maps suffice.
Increase all exponents further if necessary to use a common
positive $N$.

The powers $f_i^N$ still generate the unit ideal since otherwise
one maximal ideal would contain all of them and hence all the
$f_i$. Choose coefficients $a_i$ with $\sum_i a_i f_i^N=1$.
Use $a_i$ in the third factors to sum the decompositions, or
use $a_i$ in the third maps on separate copies to obtain the
single diagonal. This proves the claim even when $A$ has zero
divisors. The vanishing of discrepancies is needed in this
generality, since a map to a localization can have nonzero
kernel.

Suppose instead that certificates at these fixed bounds are
given to exist over each local ring $A_{\mathfrak m}$ for
maximal ideals $\mathfrak m$. For each $\mathfrak m$ their
finitely many entries use a common denominator outside
$\mathfrak m$. Clearing it in the equations, finitely many
equalities remain true after multiplying by a further element
outside $\mathfrak m$. The product $f$ of these two elements
then gives certificates over $A[1/f]$. The collection of all
such $f$ generates the unit ideal since it meets the complement
of every maximal ideal. A finite subcollection does also, by
taking one expression of one in that ideal. This yields a
finite $b$ as above. On grouped powers one can use the same
$b$ by taking powers of the localized certificates. If there
is a restriction to $\Delta_2$ over $A$,
reserve $\lceil\log_2 b\rceil$ copies to supply $\Delta_b$.
This gives a subrank estimate within a constant factor of
$n_0^k$ for all sufficiently large $k$. The rank estimate
is at most $b r_0^k$ throughout.

\subsection{A consequence for local growth rates}

For completeness we extract a general consequence of the last
argument. The rank assertion is a localization formula of the
kind proved by Sheshadri~\cite[Theorem 4.1]{Sheshadri}. The
subrank assertion uses a global diagonal to combine local
restrictions. We give both arguments to specify the difference
in the hypotheses.

For a tensor $H$ over a nonzero commutative ring $A$ put
\[
 \begin{aligned}
  \widetilde R_A(H)&=\inf_{k\ge1} R_A(H^{[k]})^{1/k},\\
  \widetilde Q_A(H)&=\sup_{k\ge1} Q_A(H^{[k]})^{1/k}.
 \end{aligned}
\]
In the second formula below suppose $Q_A(H)\ge2$.
Then, with the extrema over maximal ideals,
\begin{align*}
 \widetilde R_A(H)&=\sup_{\mathfrak m}
                      \widetilde R_{A_{\mathfrak m}}(H),\\
 \widetilde Q_A(H)&=\inf_{\mathfrak m}
                      \widetilde Q_{A_{\mathfrak m}}(H).
\end{align*}
Here $H$ in a localization denotes its image. The indicated
infimum and supremum over powers are limits in these cases.
For rank, if a power is zero then all larger powers are zero.
Otherwise apply subadditivity to the logarithms of ranks.
For subrank, positive values allow superadditivity of the
logarithms. To see the limit directly, divide a large exponent
into copies of a fixed exponent and a bounded remainder. On
taking logarithms and dividing by the large exponent the
remainder contributes a term tending to zero. Then vary the
fixed exponent.

Extension to each localization gives one inequality in each
formula. For the other rank inequality choose a real $z$ strictly
greater than the supremum of the local rates. At each maximal
ideal choose a positive exponent $k$ such that the local rank
at that exponent is strictly below $z^k$. The certificate
exists on some $A[1/f]$ with $f$ outside that maximal ideal.
Select finitely many such $f_i$ generating the unit ideal,
with exponents $k_i$ and achieved ranks $r_i<z^{k_i}$.
Let $K$ be a common multiple of the $k_i$. At exponent $K$
use powers of the local decompositions to achieve a common
upper bound
\[
                        r_*=\max_i r_i^{K/k_i}<z^K.
\]
At exponent $jK$ the patching argument gives rank at most
$b r_*^j$, where $b$ is the number of chosen elements. If
$r_*=0$ the tensor power vanishes globally. Otherwise taking
roots gives a rate at most $r_*^{1/K}<z$. Let $z$ decrease to
the required supremum.

For the other subrank inequality choose $0<z$ strictly below
the infimum of the local rates. Use the same finite-cover
argument on restrictions with local sizes $n_i>z^{k_i}$.
At exponent $K$ the common size can be taken to be
\[
                      n_*=\min_i n_i^{K/k_i}>z^K .
\]
For every $j$ we have a restriction of $\Delta_b\boxtimes
H^{[jK]}$ to $\Delta_{n_*^j}$. Set $d=\lceil\log_2 b\rceil$.
For $d>0$, the first $d$ copies of $H^{[d+jK]}$ supply
$\Delta_b$, and for $d=0$ no extra copy is needed. Consequently
\[
                   Q_A(H^{[d+jK]})\ge n_*^j .
\]
Taking roots of order $d+jK$ and letting $j$ increase shows
$\widetilde Q_A(H)\ge n_*^{1/K}>z$. Let $z$ increase to the
infimum. This proof permits the local exponents to be
arbitrarily large before the finite subcollection is selected.

The same subrank proof works if some positive power of $H$
has subrank at least two. If the power has exponent $a$, reserve
$ad$ copies in the last step. In this formulation we keep
the supremum definition, since the elementary logarithm
argument assumed positive values at every power.

\chap{Decision problems on a fixed array}\label{sec:logic}

We describe the computability assertions carefully because changing
the class of admissible rings can change the meaning of a
certificate. The matrices have finitely many entries, so a
certificate can use only finitely many denominators. Fixed finite
sets of allowed primes give effective arithmetic. A general
infinite set of allowed primes need not be supplied with a
membership algorithm.

\subsection{Which decision tables can occur?}

For the rank test on any fixed pencil with split third
flattening, enumerate all lists of $r$ triples of vectors with
entries in $D_U$ when $U$ is finite. Every tensor equality is
decidable by clearing denominators, so the successful inputs
are c.e. Likewise enumerate three rectangular matrices and test
their image at $\Delta_n$. Inclusions of prime sets preserve both
positive answers by the same certificates.

Thus the two lists in Theorem~\ref{thm:main} are subject to
necessary constraints even if there were no demands on format,
sparsity or common input location. They are also sufficient.
If only truth values of one prescribed instance are of interest,
the possible sets of successful $U$ inside $S$ are exactly the
upper sets in the Boolean lattice, independently for the two
questions. To prescribe an upper set, use either the program
that immediately accepts everything or the program that accepts
nothing at each node, as appropriate.

A different question is whether such a truth table can be
\emph{read} from the tensor. Even with only two primes and
only one unknown node the answer can encode the halting problem.
The distinction is between providing an enumeration procedure
whose behavior realizes the desired table and knowing the
completed table algorithmically.

\begin{example}[An antichain of independent inputs]\label{ex:antichain}
Let $s=|S|\ge2$ and $h=\lfloor s/2\rfloor$.
For each $V\subseteq S$ of size $h$ give two program indices
$i_V,j_V$. The combined input is the list of indices in a fixed
order. At subsets of size less than $h$ neither system accepts.
At size greater than $h$ both do. At $V$ itself require the
$i_V$th program and the $j_V$th program respectively to halt
on empty input. This satisfies both monotonicity conditions.

There are $2\binom{s}{h}$ questions at the middle layer. None of
the other answers, even if all are supplied correctly, suffices
for an effective decision at a specified one of these coordinates.
Fix every other program to give known answers and vary just
the remaining index. A decider for that coordinate would decide
halting. More generally every assignment of truth values at
the middle layer occurs by using trivial halting or nonhalting
programs. The dimensions of the tensor have no dependence on $s$.
\end{example}

An infinite $U$ always contains a prime outside the finite list,
so an encoded input succeeds in both tests there. This specific
conclusion follows from the construction. For arbitrary tensors
one still has a useful finite dependence for a positive instance.

\begin{lemma}
For any fixed integral tensor $H$ and any set $U$,
\begin{align*}
 R_{D_U}(H)&=\min_{V\subseteq U,\ V\text{ finite}}R_{D_V}(H),\\
 Q_{D_U}(H)&=\max_{V\subseteq U,\ V\text{ finite}}Q_{D_V}(H).
\end{align*}
\end{lemma}
\begin{proof}
A witnessing list or restriction at the extremum over $D_U$
uses only finitely many primes. The other inequalities follow
by extension.
\end{proof}

This lemma does not say that there is one finite list that works
simultaneously at all $U$. For instance in a scalar restriction
the possible denominators are controlled by the divisors of
one integer. For the encoded inputs the finite lattice is part
of the prescription and the behavior beyond it has a separate
positive construction.

\subsection{Completeness at each prescribed product size}

Use a standard enumeration $\varphi_i$ of partial computable
functions of one natural variable. Put
\[
       K=\{i:\varphi_i(i)\text{ halts}\}.
\]
This is c.e. by parallel simulation. A decision procedure would
give a program that halts at $j$ just when the procedure
predicts nonhalting at $j$, contradicting its behavior at its own
index. Every c.e.\ set reduces to $K$ by compiling a program
that ignores its input and waits until a given number appears
in an enumeration. This is the usual diagonal argument in the
computability theory originating with Turing~\cite{Turing}.

\begin{corollary}
For every fixed finite $U$ and fixed $k\ge1$, the following
two problems on the positive parameters of the pencil are
c.e.-complete.
\begin{enumerate}
\item Is $R_{D_U}(T(e)^{[k]})=r^k$?
\item Is $Q_{D_U}(T(e)^{[k]})=n^k$?
\end{enumerate}
Either remains complete among a computable sequence of encoded
inputs with a fixed positive answer to the other question.
\end{corollary}
\begin{proof}
The split flattening and the dimension bound apply to all
positive parameters. Equality is therefore enumerable by
certificates even outside the encoded subfamily. For hardness
choose $S=U$ and put the same halting test at every subset
for the chosen question. Give the other question unconditional
success. Use Theorems~\ref{thm:main} and~\ref{thm:prod}.
\end{proof}

One can also force all powers to encode the same \emph{false}
equality while formal refutations of it are unavailable in a
specified sound theory. Here soundness need only apply to the
comparison sentences in question and their negations.

\begin{proposition}\label{prop:logic}
Fix an effectively enumerable theory sound on these comparisons.
For each positive integer $b$ there is a single encoded input
and $b$ incomparable localizations at which both strict
inequalities
\[
 R_{D_V}(T(e)^{[k]})>r^k,\qquad
 Q_{D_V}(T(e)^{[k]})<n^k
\]
are true for every standard $k\ge1$ and none of these sentences
or their negations is provable in the theory.
\end{proposition}
\begin{proof}
Use $b$ distinct singleton prime sets and their union as the
programming set. At the empty set both systems always fail.
At the singletons both use the diagonal test $x\in K$, and
at larger subsets both always succeed. Let $e(x)$ be its
fixed computable encoding. Fix the arithmetic formulas for
the displayed comparisons by quantifying over rational vectors
with denominator factors in the indicated finite set. Tensor
powers are ordinary finite arrays in these sentences.

Write a program that on input $x$ computes $e(x)$ and lists
all the displayed strict sentences for this value over all
positive powers and the chosen singletons. In parallel it
enumerates the theorems, halting if the two lists have a string
in common. Let $i$ be its index. If it halts on $i$, both
equalities hold at every one of those locations and powers.
The located theorem is then false, contrary to soundness.
So it does not halt, all the strict sentences are true and
none has been proved. Soundness rules out proofs of the
negations as well.
\end{proof}

\subsection{Sharp one-copy approximation thresholds}

Suppose an estimator may output an exact algebraic number. On
the encoded inputs at a fixed finite $U$ the best worst-case
additive error for either quantity is $1/2$. The best symmetric
multiplicative factors, using the convention $z/c\le y\le cz$
for true value $z$ and estimate $y$, are
\[
              \sqrt{(r+1)/r},\qquad
              \sqrt{n/(n-1)}
\]
respectively. Indeed the midpoint or geometric mean of the two
possible values attains each bound. A strictly better estimator
would put its outputs on opposite sides of the corresponding
separator and decide the relevant equality. The same lower
bound holds for computable real estimates, since a strict
separation is eventually detected from convergent error bounds.

For algorithms returning actual vector lists, the best uniform
ratios are $(r+1)/r$ for rank and $n/(n-1)$ for subrank, using
optimum divided by attained size in the maximization problem.
The construction supplies a length-$r+1$ list and a size-$(n-1)$
restriction without solving the programs. Alternatively one
can simply enumerate certificates at those bounds on encoded
inputs. Improving either ratio would force the exact extremal
size on every successful input, which is detected by inspecting
the returned list.

\chap{Reading the outputs of a computation}\label{sec:witness}

The equality tests have a witness version. There is a small
asymmetry between the two extractions. For rank the auxiliary
slices select independent pivot products. For subrank the
auxiliary first and second modes select matched pairs of columns.
These numbers need not agree.

\subsection{What is recorded}

Let $U\subseteq S$ and denote the exact sets of accepted records
by
\[
\begin{aligned}
 \mathscr A_U(x)&=\{(V,o):V\subseteq U,\ (x,o)\in\mathcal A_V\},\\
 \mathscr B_U(x)&=\{(V,o):V\subseteq U,\ (x,o)\in\mathcal B_V\}.
\end{aligned}
\]
A record specifies both the output and the sublist of primes
that sufficed to justify it. Projecting either record set onto
$o$ gives the full output fibre for $U$, by monotonicity.
A normalized solution in the relevant system over $D_U$ gives a
record by the following finite operations.
\begin{enumerate}
\item In the first system divide the stored coordinates by $e$
in the fraction field. The fourth powers certify membership in
$D_U$ of all main unknowns. In the second system no division
by $e$ occurs.
\item The only possible active clause is the polynomial clause.
Read the output $o$ and the integer $m$ there. The tests of
Section~\ref{s:1} force integrality of both.
\item Read $V$ as the set of prime divisors of $m$, empty when
$m=1$. The equation $my=1$ forces $V\subseteq U$. The representing
polynomial certifies membership in the indicated record set.
\end{enumerate}
Conversely any such record can be lifted using integer witnesses
for all main unknowns except $y=1/m$. This includes all selector
and test variables. For the additional first-system tests on $y$
we use that $q$ lies outside $S$, hence $y$ is integral at $q$.
All auxiliary witnesses of those tests may be chosen integral,
even though $y$ itself may have a denominator. This precise
choice of representatives will be used in Section~\ref{sec:clear}.

Writing $x$ for an input and $x_i$ for entries of a normalized
left vector in this section causes no ambiguity, since an input
is always scalar. All pivot readings are made after undoing the
fixed integral basis changes. A normalized matrix has a distinguished
unit entry. Its column and row through that entry recover the
two vectors independently of the scaling of any initial factors.

\subsection{Freedom in the rank test}

\begin{theorem}\label{thm:outputR}
Suppose the third flattening of $Z$ splits and $R_{D_U}(Z)=c$,
the number of third slices. From every length-$rc$ decomposition
of $T(e)\boxtimes Z$ one can extract $c$ ordered records from
$\mathscr A_U(x)$. Every ordered $c$-tuple of such records occurs.
\end{theorem}
\begin{proof}
Order a decomposition by its given list. In the proof of
Section~\ref{s:5} exactly $c$ columns have a nonzero first-pivot
block $H_i$. Each corresponds to a product
\[
                L_i\otimes H_i
\]
with $L_i$ normalized, $H_i$ primitive, and $L_i$ integral over
$D_U$. To compute $L_i$ divide the evaluation at any nonzero
entry of $H_i$ by that entry. This calculation in $\Q$ is
independent of the entry used. Decode the resulting solutions
in the order of occurrence.

Conversely let $H_1,\ldots,H_c$ be any simple basis of the
auxiliary slice module. Let $K_1,\dots,K_{r-1}$ be the fixed
integral simple basis of $\ker\alpha$.
Independently choose normalized solutions $L_i$ realizing the
prescribed records. The matrices
\[
 \{K_j\otimes H_i:1\le i\le c,\ 1\le j<r\}
 \quad\text{and}\quad
 \{L_i\otimes H_i:1\le i\le c\}
\]
give a simple basis. Indeed modulo the kernel the second list
projects to $H_1,\ldots,H_c$, and the first list is a basis of
that kernel. Taking coefficients of the original slices gives
the required third vectors. Order the second list as prescribed.
\end{proof}

This proof permits the choices $L_i$ to differ arbitrarily. A
product of a single decomposition of $T$ with one of $Z$ would
give identical records in these positions. Allowing unrestricted
decompositions gives the larger set of assignments described by
the theorem.

\subsection{Freedom in the subrank test}

\begin{theorem}\label{thm:outputQ}
Suppose $Z'$ has format $m\times m\times c'$ with $Q_{D_U}(Z')=m$.
Any restriction of $T(e)\boxtimes Z'$ to $\Delta_{nm}$ supplies
$m$ ordered records from $\mathscr B_U(x)$. Every such list
can be prescribed.
\end{theorem}
\begin{proof}
Take inverse basis matrices as in Lemma~\ref{lem:diag}. The
private and isolated positions in Section~\ref{s:6} are
intrinsic. For instance a prescribed left private row has
at least $m$ columns with nonzero entry in its block, since those
rows have rank $m$. For all of them the right vector is supported
on a fixed space of dimension $m$. Thus there are exactly $m$
such columns by independence on the right. The same count on
the other side and on the isolated blocks leaves exactly $m$
positions. Equivalently, these are the columns with a nonzero
$(b,0)$ block of the outer product. The two bases on this block
permit the same rational normalization as in the rank test.
Read in order of the output diagonal.

For the converse take products $u_iv_i^{\mathsf T}$ in the slice
module of $Z'$ with both lists bases. In the first tensor take the
$n-1$ private and isolated units. Use each of their products
with every $u_iv_i^{\mathsf T}$. Supplement this list with
\[
                   L_i\otimes (u_iv_i^{\mathsf T}),
                   \qquad 1\le i\le m,
\]
where $L_i$ are second-system normalized products realizing the
chosen records. In the first mode the first $(n-1)m$ vectors form
a basis off row $b$, and the remaining vectors project onto the
basis $(u_i)$ in row $b$. In the second mode column zero and
$(v_i)$ play these roles. All outer products are in the product
slice module and the two bases are unimodular. Apply
Lemma~\ref{lem:diag}, using the prescribed order.
\end{proof}

\subsection{Quantifiers on the auxiliary choices}

The two theorems concern one specified slot in a product. In
particular if all other slots in a product pass a given test, an
arbitrary equality witness at the product yields records in that
slot. The same extraction can be made successively with each
individual slot designated. The independent surjectivity assertion
for one slot imposes no simultaneous prescription in the other
slots. For example, in a rank decomposition, a column with all
pivot entries nonzero participates in several readings. There is
no reason to identify the coordinate lists read in different slots.

A more modest simultaneous assertion always holds. Given one
record per slot, choose the indicated normalized solutions at
each slot and tensor the resulting witnesses. Every reading at
that slot then has the designated value. This is also enough to
recover the exact range of minimum and maximum output questions
for one positive power.

\chap{The cost of clearing denominators}\label{sec:clear}

A scalar may destroy a split inclusion. This is why the auxiliary
rank theorem cannot simply be applied to the tensor $[a]$ for a
nonunit $a$. We now keep track of the entire cost of losing
splitness this way. The primes used in a multiplier must lie
inside the programmed list for each of the inputs under study.

\subsection{The feasible exponent sets}

Take a finite set $S$ of primes contained in the programming set
of each tensor in a list $T_1,\ldots,T_k$. We work over $\Z$.
Write $x_i,e_i$ for the input and its encoded value in slot $i$,
and use the slot's own record set $\mathscr A^{(i)}_S(x_i)$.
For $a\in\N^S$ put $d(a)=\prod_{p\in S}p^{a_p}$. Define
\[
 \mathcal D(T_1,\ldots,T_k)
 =\{a\in\N^S:R_\Z(d(a)\,T_1\boxtimes\cdots\boxtimes T_k)=r^k\}.
\]
A scalar may be attached to any one tensor in this notation.
Rank is bounded below by $r^k$ over $\Q$, so these sets are
upward closed. For a record $(V,o)$ in slot $i$ define
\[
 h_i(V,o)_p=
 \begin{cases}
 2L\big(4(1+|o|)-\ord_p(e_i)\big),&p\in V,\\
 0,&p\notin V .
 \end{cases}
\]
Here $L$ is the extra power in Section~\ref{sec:readout}.
Write $\uparrow B$ for the coordinatewise upward closure of $B$.

\begin{theorem}[Exact scalar law]\label{thm:clear}
The one-copy and product sets satisfy
\begin{align*}
 \mathcal D(T_i)
   &=\uparrow\{h_i(V,o):(V,o)\in\mathscr A^{(i)}_S(x_i)\},\\
 \mathcal D(T_1,\ldots,T_k)
   &=\mathcal D(T_1)+\cdots+\mathcal D(T_k).
\end{align*}
The sum is the Minkowski sum in $\N^S$, empty if any summand is
empty. In particular at a single permitted prime the least exponent
for a power, whenever finite, is exactly the exponent of the power
times the least exponent for one copy.
\end{theorem}

\subsection{A lower bound at the normalized matrix}

For a rational matrix $X$ put
\[
 \delta_p(X)=\max\bigl(\{0\}\cup
                 \{-\ord_p(X_{ij}): X_{ij}\ne0\}\bigr).
\]
This is the least exponent for clearing at $p$. For any matrices
$X,Y$ each having a unit coordinate equal to one,
\[
            \delta_p(X\otimes Y)=\delta_p(X)+\delta_p(Y).
\]
Indeed the minima of the valuations in the two arrays are
nonpositive. The minimum in the product is their sum, attained
by choosing a minimizing entry of each independently.

For a normalized first-system matrix over $D_S$, read its record
$(V,o)$. For $p\in V$ we have
\[
 \ord_p(y)=-(1+|o|),\qquad
 \ord_p(Y_y)=\ord_p(e)-4(1+|o|)<0 .
\]
The entry whose two wire indices are both $Y_y^L$ is its square.
Consequently $\delta_p(X)\ge h(V,o)_p$. This includes the
factor two from the two vector sides.

Conversely, choose an intended solution with the given record,
using the integral auxiliary coordinates described in
Section~\ref{sec:witness}. For $p\in V$ only the two stored
coordinates $X_y,Y_y$ can have negative valuation. Their valuations
are bounded below by $\ord_p(Y_y)$. Every wire before the final
power chain is an integer polynomial in those two values of total
degree less than $L$, with integral coefficients after substituting
the other stored inputs. Even if cancellation occurs its valuation
is at least $L\ord_p(Y_y)$. The final powers through $L$ and
their copies obey the same bound. The degree count treats the
fixed input $e$ as an integral coefficient. Thus both vector lists
have minimum valuation exactly $L\ord_p(Y_y)$. At primes outside
$V$ the construction is integral. We have proved simultaneous
attainment of $\delta_p(X)=h(V,o)_p$ at every prime.

\subsection{Forcing an all-pivot column}

For clarity we give the needed descent from a scaled decomposition
as a separate lemma. The different slots may use different
distinguished primes.

\begin{lemma}\label{lem:allpivot}
Suppose $d=d(a)$ and the scaled product has a length-$r^k$
integral decomposition. Among its first-two-mode matrices there
is a product
\[
                  b X_1\otimes\cdots\otimes X_k ,
\]
where each $X_i$ is a normalized first-system matrix over $D_S$
and $b\in\Z\setminus\{0\}$ divides $d$.
\end{lemma}
\begin{proof}
Over $D_S$ divide the third vectors by $d$. By
Lemma~\ref{lem:basis} the simple columns form a split basis.
In slot one, Section~\ref{s:5} singles out exactly $r^{k-1}$
nonzero first-pivot blocks. They form a simple basis of the
remaining slice module over $D_S$, and the original columns
above them have the form $X_1\otimes H$, one normalized $X_1$
for each such block $H$.

These $H$ have integer entries. The integral span of the $H$
contains $d$ times every remaining slice, since projecting the
original scaled slices to the first pivot has this property.
The blocks with zero projection contribute nothing. This is a
decomposition of the scaled remainder at its bound, regardless
of whether its integral flattening splits.
Iterate this argument through the remaining slots. At the end
there is a single nonzero scalar $b$ in the all-pivot position.
Its integral span contains $d$. Reading back its successive
ancestors gives the stated product. In the one-slot case this is
just the single pivot column with pivot dividing $d$.
\end{proof}

This proof localizes before applying the rank test and projects
the original integer coefficients afterwards. Applying the
rank test directly at a nonsplit flattening would leave both
the count and the primitivity of the columns unjustified.

\subsection{Proof of the scalar law}

For $p\in S$ the column of Lemma~\ref{lem:allpivot} gives
\[
 a_p\ \ge\ \ord_p(b)\ \ge\
       \sum_i \delta_p(X_i)\ \ge\ \sum_i h_i(V_i,o_i)_p.
\]
The records are the same for all $p$ since they are read from
the same column. This proves the required necessity, including
the single tensor case.

For one record choose the normalized $X$ simultaneously attaining
all the denominator exponents, and put $d_0=d(h(V,o))$. Both
normalized vectors become integral after multiplication by the
integer with prime exponents $h(V,o)_p/2$. Their product is
$d_0 X$. It lies in the integral slice module and has pivot $d_0$.
Together with the integral simple basis of $\ker\alpha$ it spans
the scaled slices. Indeed subtracting $d_0 X$ from $d_0 D_a$
gives an integral kernel element. Thus $d_0 T$ has rank $r$.
Tensoring these one-copy decompositions and absorbing any further
scalar into a third vector in each term proves sufficiency.
This proves Theorem~\ref{thm:clear}.

\subsection{An arithmetic consequence}

For a fixed tensor write $B_T(a)=R_\Z(aT)$ for positive integers
$a$. Fix $p=3$ and use the programming set $\{3\}$ in every
input. Use a first relation with no records for the empty set,
and at $\{3\}$ let the unique output, if any, be the value of
a specified partial computable function $\varphi$ on $x$.
At inputs in its domain the exact least $h$ with $B_T(3^h)=r$
is
\[
                 8L(1+|\varphi(x)|),
\]
since $3$ does not divide the encoded value. At other inputs
the rank stays $r+1$ at every such multiplier. The latter exact
statement follows from the one-copy upper bound over $\Z$,
which is preserved by scaling. Over $\Z[1/3]$ equality is
equivalent to convergence.

Choose $\varphi(x)$ to return the number of steps before the
$x$th program halts on input $x$, undefined if it runs forever.
Any total computable bound on the finite stabilization indices
in terms of $e$ would give a total time bound by first computing
the encoding. Bounded simulation would decide the diagonal
halting problem. This proves the nonexistence statement from the
introduction. It applies equally to a proposed bound in terms of
the bit length of $e$, and remains true at any fixed positive
grouped power by the scalar law.

\begin{example}[Two incomparable costs]
Choose two odd primes $p,t$ and require an output $0$ when
$p$ is available and an output $2$ when $t$ is available,
allowing both outputs when both primes are inverted. No output
is requested at $\varnothing$. The two minimal exponent vectors
in the order $p,t$ are
\[
              (8L,0),\qquad (0,24L).
\]
A record with both primes gives a dominated vector. At power
$k$ the minimal vectors are exactly
\[
                 (8Lj,24L(k-j)),\qquad 0\le j\le k .
\]
They are pairwise incomparable. One cannot optimize both coordinates
separately and combine the individual minima.
\end{example}

\subsection{A nonscalar factor and a scalar budget}

There is a useful extension of the scalar law. It distinguishes
the ability of an auxiliary tensor to pass an extremal test over
a localization from its ability to do so with a given denominator
budget. Let $Z$ be an arbitrary integral tensor with $c$ split
third slices, and let $G=T_1\boxtimes\cdots\boxtimes T_k$.
For any integral tensor $H$ with $t$ split third slices write
\[
      \mathcal E_S(H)=\{a\in\N^S:R_\Z(d(a)H)=t\}.
\]
In particular $\mathcal E_S(G)=\mathcal D(T_1,\ldots,T_k)$.
The same convention for $S$ as in Theorem~\ref{thm:clear}
remains in force. There is no programming hypothesis on $Z$.

\begin{theorem}\label{thm:auxclear}
One always has
\begin{align*}
 \mathcal E_S(G)+\mathcal E_S(Z)
      &\subseteq\mathcal E_S(G\boxtimes Z),\\
 \mathcal E_S(G\boxtimes Z)
      &\subseteq \mathcal E_S(G)\cap\mathcal E_S(Z).
\end{align*}
If $\mathcal E_S(G)$ has a least element in the coordinatewise
order, then
\[
            \mathcal E_S(G\boxtimes Z)=
                    \mathcal E_S(G)+\mathcal E_S(Z).
\]
This equality also holds if $\mathcal E_S(G)$ is empty or
$R_\Z(Z)=c$. In particular it holds for a single permitted
prime without further assumptions.
\end{theorem}
\begin{proof}
The first inclusion follows by tensoring the two scaled
decompositions and using the rational flattening lower bound.
For the converse take $a\in\mathcal E_S(G\boxtimes Z)$ and
write $d=d(a)$. Over $D_S$ the scalar $d$ is a unit. Repeat
the projections in Lemma~\ref{lem:allpivot} with $Z$ left
as the final factor. At each stage the remaining slices are
split before scaling, and the projected integral products
still span the scaled remaining slices. At the final stage
there are exactly $c$ matrices $H_1,\ldots,H_c$, integral
outer products because they are blocks of the original
integral outer products. They are independent over $\Q$ and
span $d$ times the slices of $Z$ over $\Z$. This gives
$a\in\mathcal E_S(Z)$.

Let $u_j>0$ be the gcd of the entries of $H_j$.
The primitive matrix $K_j=H_j/u_j$ belongs to the rational
slice space of $Z$ and has integer entries. It therefore
belongs to the integral slice module, by applying the integral
left inverse of the flattening to recover its coefficients.
Consequently $d K_j$ belongs to the integer span of the $H_i$.
In the rational basis its unique expansion has just the
coefficient $d/u_j$ at index $j$. This proves $u_j\mid d$.

For each $j$ the initial product above $H_j$ has the form
\[
                  X_{1j}\otimes\cdots\otimes X_{kj}\otimes H_j,
\]
with the usual first-system normalization. At $p\in S$ take
the minimum valuation in each matrix. Integrality gives
\[
             \ord_p(u_j)\ \ge\
                    \sum_{i=1}^k\delta_p(X_{ij}).
\]
Using the records read from these very matrices at all the
primes gives
\[
          (\ord_p u_j)_{p\in S}\in\mathcal E_S(G)
\]
by Theorem~\ref{thm:clear}. Divisibility now puts $a$ in
$\mathcal E_S(G)$, proving the second inclusion.

If $b$ is the least element of that set, the single integer
$d(b)$ divides \emph{every} $H_j$ entrywise. Divide the final
list by $d(b)$. Its elements are still integral simple matrices.
Indeed an integral matrix of rational rank one is an integral
outer product. Choose the primitive direction of one nonzero
column. Every other column is an integer multiple of it by
B\'ezout. The divided list spans the slices of $d(a-b)Z$, so
$a-b\in\mathcal E_S(Z)$. This gives the asserted equality.
If $R_\Z(Z)=c$ then $\mathcal E_S(Z)=\N^S$ and the inclusions
coincide by upward closure. The empty case is immediate, and a
nonempty subset of $\N$ always has a least element.
\end{proof}

\begin{corollary}
Fix one prime $p$ from every programming list, meaning a prime
in their intersection. For a tensor $H$ with $t$ split third
slices put
\[
  \tau_p(H)=\min\{a\ge0:R_\Z(p^a H)=t\},\qquad
  \min\varnothing=+\infty .
\]
Then for every split auxiliary tensor $Z$ as above,
\[
          \tau_p(G\boxtimes Z)=\sum_{i=1}^k\tau_p(T_i)+\tau_p(Z).
\]
\end{corollary}
\begin{proof}
Apply the theorem with $S=\{p\}$ and take minima in
Theorem~\ref{thm:clear} as well. An empty summand gives
infinity on both sides.
\end{proof}

This calculation allows the auxiliary tensor to have an
arbitrary integral rank above its flattening bound. The
finite value of $\tau_p(Z)$ just says that its rank meets
that bound after inverting $p$. To see the equivalence directly,
clear powers of $p$ in the finitely many vectors of a minimal
decomposition over $\Z[1/p]$ and equalize the total powers
across the terms.

For more than one prime, the least-element condition enters
at a specific step. Different columns $H_j$ can have different
vectors of minimum valuations. If the permitted set has
incomparable minimal vectors then the componentwise minimum
of all those column vectors may be infeasible for $G$.
The argument with common division therefore only gives the
intersection bound in full generality.

\chap{Denominators under repetition}\label{sec:asymclear}

Consider one tensor with a nonempty exponent set
$\mathcal D=\mathcal D(T)$ as in Theorem~\ref{thm:clear}. Its
iterated rank thresholds have a simple convex limit even though
the one-copy feasible set is discrete. We describe the limit,
the finite errors and a computability obstruction. In this
section $S$ is nonempty and $s=|S|$. Coordinates are indexed
by the primes themselves.

\subsection{The finite minimal list}

For each successful subset $V\subseteq S$ take the least
absolute value of an output of its program on $x$. The minimum
exists by well-ordering. The vector from that record is
coordinatewise at most the vectors of all the other records
using $V$. Retain those vectors, removing any that are
coordinatewise dominated by a different vector in the list.
Call the resulting finite set $B$. Then
\[
      \mathcal D=B+\N^S,\qquad 1\le |B|\le 2^s.
\]
There is no effective termination assertion in this construction
of $B$. An enumeration may eventually improve an output seen at
a very early stage, and an entirely new successful subset may
first be seen late.

Define the real upper set
\[
     \mathcal P_T=\operatorname{conv}(B)+\mathbb R_{\ge0}^S .
\]
For $k\ge1$ let $\mathcal D_k$ be the clearing exponents required
to attain $r^k$ for $T^{[k]}$. The scalar law gives the exact
formula
\[
  \mathcal D_k=
  \left\{\sum_{b\in B}n_b b+v:
    n_b\in\N,\quad \sum_{b\in B}n_b=k,\quad v\in\N^S\right\}.
\]
For every real price vector $\lambda\ge0$ we have
\[
 \inf_{a\in\mathcal D_k}\frac{\lambda\cdot a}{k}
     =\min_{b\in B}\lambda\cdot b.
\]
The inequality in one direction follows by averaging and in
the other by taking the same minimizing record in every slot.
The price vector with entries $\log p$ gives the least logarithm
of a positive scalar supported on $S$, divided by $k$.

\begin{proposition}\label{prop:round}
Let $M=\max_{b\in B}\|b\|_\infty$. The sets $k^{-1}\mathcal D_k$
lie in $\mathcal P_T$. Each point $z\in\mathcal P_T$ is
coordinatewise dominated by some $k^{-1}a$, $a\in\mathcal D_k$,
with
\[
       \|k^{-1}a-z\|_\infty\le \frac{sM+1}{k}.
\]
Consequently the Hausdorff distance in the maximum norm tends
to zero even though these sets are unbounded.
\end{proposition}
\begin{proof}
Inclusion follows from the exact formula. Write
$z=\sum_{i=1}^t\theta_i b_i+u$ with $u\ge0$, $\theta_i\ge0$ and
$\sum_i\theta_i=1$. We may suppose $t\le s+1$. Indeed if
there are more positive coefficients, take a nonzero linear
dependence among the vectors $(b_i,1)$ and add a multiple
of its coefficients until the first weight vanishes, preserving
the sum and nonnegativity. Iterate.

Round each $k\theta_i$ down and distribute the remaining at
most $t-1$ copies to reach total $k$. Call the resulting sum
of $k$ vectors $b'$. The additions can increase a coordinate
above the desired $k$ times the convex combination by at most
$sM$. Increase each coordinate of $b'$ separately to at least
the ceiling of $kz$ there, using the allowed nonnegative
integer vector $v$. Since $u\ge0$ this increase can exceed
the target by less than one whenever it is needed. This proves
the assertion.
\end{proof}

For products of different inputs with the same allowed primes
the price minima add. The preceding proof also gives a deterministic
plotting rule once the actual minimal lists are known. This
qualification is essential for the next result.

\subsection{A decision hidden in a bounded frontier}

Even a guarantee of nonempty feasible sets and a common explicit
upper bound on all minimal vectors does not give an effective
description of the boundary.

\begin{theorem}\label{thm:convex}
For a fixed pair of odd primes there is a computable input family
such that $\mathcal P_T$ always contains a specified point and
all its minimal generators have norm bounded by a constant.
No algorithm can on every input approximate
\[
       \min_{u\in\mathcal P_T}(u_1+u_2)
\]
to additive error less than $8L$. The same conclusion holds
for the normalized minimum over any prescribed positive power.
\end{theorem}
\begin{proof}
Use $S=\{3,5\}$. At the empty subset give no output. At
$\{3\}$ and $\{5\}$ give output $3$. At the full subset give
output $3$ unconditionally and also output $0$ if the input
program halts on its own index. These prescriptions are monotone.
Since $3,5$ do not divide the encoding integer, the two fixed
axis points are $(32L,0)$ and $(0,32L)$. The full subset can
supply $(32L,32L)$, which is dominated, and supplies $(8L,8L)$
exactly on halting. Thus the price minimum is $32L$ or $16L$,
with the smaller value on halting. The point $(32L,32L)$ belongs
to both sets. A strict error below $8L$ separates the two
answers by comparison with $24L$. The price formula already
proved transfers the same gap to every power.
\end{proof}

A constant estimate at the midpoint attains error $8L$ in this
example. In particular the precision issue is visible at one
fixed scale and in two coordinates. The unknown object is the
boundary of a set of denominators for a fixed tensor format.
The two numerical exponential rates in Theorem~\ref{thm:rate}
remain unchanged throughout the example.

\subsection{The analogous formula over a smaller localization}

Let all programming sets contain a finite set $S_0$, fix
$U_0\subseteq S_0$, and work initially over $D_{U_0}$.
The scalar multipliers now use $S=S_0\setminus U_0$. For a
record at $S_0$ discard the coordinates of $h(V,o)$ indexed by
$U_0$. Then the one-copy upward closure and the product formula
hold with exactly these projected vectors.

To verify this, localize the scaled decomposition further at
$S$. Apply the normalization argument over $D_{S_0}$ and keep
track of the $D_{U_0}$-linear span at every projection. The
final scalar $b$ divides the chosen multiplier in $D_{U_0}$,
so the same valuation inequalities hold at all primes of $S$.
The positive construction uses the same integral auxiliary
witnesses. Its factors may already have the discarded
denominators, which are now allowed. This gives the claimed
formula. In particular partial clearing followed by localization
commutes with taking the upward closures in the theorem.

\chap{Avoiding the prime-distribution input}\label{sec:alternative}

The proof of Lemma~\ref{lem:sieve} is the only use of distribution
theorems for primes. In this section we give an alternative
construction for prescribed finite lattices. It uses an elementary
squarefree sieve in place of that lemma. It continues to realize
arbitrarily many independent predicates in fixed format. The
distinction is in the order of the quantifiers concerning rank
products.

\begin{theorem}[A bounded number of auxiliary slices]\label{thm:budget}
Fix a positive integer $c_0$. There is one pencil, depending on
$c_0$, with all the conclusions of Theorem~\ref{thm:main}.
The subrank product test of Theorem~\ref{thm:prod} holds without
any new hypothesis. The rank product test holds for $c\le c_0$.
The exponential rates at every encoded input are again $r,n$.
The construction uses no estimates for primes in arithmetic
progressions or for divisors of shifted primes.
\end{theorem}

We give the modifications in full. This theorem does not require
the output refinement, so here the programs are predicates.
We use a rank construction with many alternatives chosen so that
any $c_0+1$ rational points have a common reduction at some prime.
The prime may depend on those points.

\subsection{A finite family of shifts}

Choose an odd integer $l>c_0+1$, put $M=8l+3$, and define
\[
 L_0=8\prod_{\substack{3\le p\le M\\p\ \mathrm{prime}}}p .
\]
For the tuple code $h$ choose the least prime $r_0>M$ outside
$S$. Use the new odd integer
\[
 B=r_0^{h+3}\prod_{\substack{p\in S\\p>2}}p
        \prod_{\substack{3\le p\le M\\p\notin S,\ p\ \mathrm{prime}}}p^3 .
\]
As before set $b=2B$. We seek a large $u>0$. The input and
the shifts are
\[
 \begin{aligned}
 e&=2u+4u^2B^2,\qquad a=1+ub^2,\\
 E_i&=e+iL_0\quad(0\le i<l),\qquad
 P=\prod_{i=0}^{l-1} E_i .
 \end{aligned}
\]
The extra denominators will be
\[
                 m_1=P-1,\qquad m_2=(P-1)^2+4 .
\]
Require $u\equiv1\bmod8$ if $2\in S$ and $u\equiv5\bmod8$
otherwise. Then all $E_i$ have valuation one at two and
$E_i/2\equiv3\bmod4$. Two distinct $E_i$ have no common odd
prime factor once all primes at most $M$ are excluded. Indeed
such a factor divides $(i-j)L_0$.

At every odd prime $p\le M$ impose a nonsquare residue for
$e$ with $e^l\ne1$ and $(e^l-1)^2+4\ne0$. Here $e\equiv2u\bmod p$
and $P\equiv e^l\bmod p$. For $p\equiv3\bmod4$ use $e=-1$.
For $p\equiv1\bmod4$ take any nonsquare $v$. Both $v$ and $-v$
are nonsquares. Their $l$th powers are opposite nonsquares since
$l$ is odd, so neither is one. They cannot both solve
$(z-1)^2+4=0$, whose two roots would sum to two. This proves
that the choice is possible at every such prime.

At larger odd $p\in S$ still $e\equiv2u\bmod p$. Exclude the roots
of
\[
                 P(P-1)((P-1)^2+4)
\]
as a polynomial in $e$. Its degree is $4l$ and there are more
than $4l$ nonsquares to choose from. We have ensured that all
odd members of $S$ avoid $P,m_1,m_2$ and are nonsquare places
for $e$. The two $m_i$ are coprime since $m_1$ is odd. They
are also coprime to $P$, since a prime dividing both $P$ and
$m_2$ would be five.

\subsection{The squarefree sieve}

At each yet unrestricted odd prime $p>M$, each polynomial
$2u+4u^2B^2+iL_0$ has at most two roots modulo $p$. This includes
$p\mid B$ since the linear coefficient remains two. Hence at
most $2lp$ residues modulo $p^2$ must be removed to ensure
squarefreeness there. This never exhausts the residue classes.
For all but finitely many primes, at most $2l$ residues need to
be removed, by simple-root lifting. Indeed the discriminants
$4-16B^2 i L_0$ are nonzero for all $i$.

Use the Chinese remainder theorem up to a fixed bound $Y$
containing all exceptional primes. The density of the integers
meeting these finite conditions is bounded below by a positive
constant independent of sufficiently large $Y$, by convergence of
$\sum_p 2l/p^2$. For $1\le u\le X$ each $E_i$ is at most a fixed
constant times $X^2$. A prime square dividing one has prime at
most $C X$ for a fixed $C$. The remaining exclusions are at most
\[
       2l X\sum_{p>Y}p^{-2} + 2l\pi(CX).
\]
For the elementary estimate $\pi(y)=o(y)$, bound the number of
primes in $(m,2m]$ by $2m\log 2/\log m$ using their product in
$\binom{2m}{m}$. Sum over dyadic intervals above $\sqrt y$
and bound smaller primes by $\sqrt y$. Taking $Y$ large and then
$X$ large proves the desired existence. Choose the least such $u$
above a bound ensuring $2\le a<e$.

The Pell recovery and the tests \eqref{eq:aux1}--\eqref{eq:aux4}
apply without change, including the identification of the code by
the one exponent of $B$ above three. The main clause may use
$m=\prod_{p\in V}p$, with output zero, since here just membership
is needed. The polynomial representing the programs uses the new
decoding and validation rules.

\subsection{A different test at many primes}

Use $l$ versions of the rank system's main part. For version $i$
put
\[
           s_i=\prod_{j\ne i}E_j,\qquad N_i=s_i/2^{l-2}.
\]
The integer $N_i$ is even and squarefree, and $N_i/2$ is one
modulo four since there are $l-1$ odd parts in the product.
To every main unknown $v$, including witnesses of the earlier
tests, append \eqref{eq:aux3} with auxiliary equations
\eqref{eq:aux2} using $N=N_i$ and
\[
             F=x^2+y^2-N_i z^2,\qquad H(v)=1+64 N_i v^2 .
\]
At each odd $q\mid N_i$ with $q\equiv3\bmod4$, these equations
force $v$ and all the auxiliary coordinates to be integral at $q$.
Indeed if $\ord_q(v)<0$ then the right hand target before
multiplication by the square $d^2$ has odd valuation with leading
unit in the square class of $N_i/q$. The binary sum on the left
has even valuation or vanishes. An odd valuation there must have
leading unit in the class of $-N_i/q$. The two classes are
different. Once $v$ is integral the same parity argument bounds
the new variables, using the integrality in \eqref{eq:aux2}.

Conversely if $v$ is integral at all odd primes dividing $N_i$,
the tests have integral auxiliary witnesses. At those primes the
target is a unit square. At two the form is isotropic since
$N_i/2$ is one or five modulo eight, hence a square or four plus
a square in $\Z_2$, and two is itself a sum of two squares.
At other primes use the finite-field lifting argument and at
infinity use indefiniteness. The local-to-global argument of
Section~\ref{s:1} and the clearing test give the witnesses.

When $U\subseteq S$ the intended main witnesses have no odd
denominator dividing $P$, so all versions lift them. For a
single odd prime $t$ outside $S$, if $t$ divides some $E_i$
omit exactly that index. All other $E_j$ avoid $t$, so this
version still admits the intended solutions with denominators
powers of $t$. For $t=2$ outside $S$, use the third main clause
as before. These observations are the reason for having many
choices of the guard.

\subsection{Storage and completion}

Store each version's activation flag and all its unknowns
multiplied by $s_i$, with separate variable lists. For each stored
value $X=s_i v$ include $Y=s_i v^b$ with a fixed integer $b>l$,
renaming this exponent if necessary to distinguish the Pell
coordinate. The equation is
\[
                     s_i^{b-1}Y=X^b .
\]
Every valuation of $s_i$ is at most $l-1$. Thus division by $s_i$
recovers an element of the ring at every noninverted prime.
The outer flags are idempotent after decoding and all inactive
coordinates must vanish. Clear the fixed numerical denominators
such as $2^{l-2}$ before making the gates.

For the two extra choices use $m_jd=1$ as before, with their
flags and $d$ stored multiplied by $P$ in the first system. These
choices require no power storage. In the second system keep the
unscaled main part with its two extra choices and no further
tests. Coprimality gives the same exclusion on $U\subseteq S$
and the same positive conclusions over local rings. In particular
a solution over $\Z[1/m_j]$ uses zero for all inactive entries.
Even when a scaling integer is sent to zero in a local ring the
cleared equations continue to hold by base change.

For the three terminal values $Z,H_1,H_2$ use the stored $d$ and
the stored activation flags of the two extra choices in each
system. At the two designated points these are $s/m_j$ and
$s\indicator_{k=j}$ with $s=P$ in the first system and $s=1$
in the second. Use a degree bound $K$ in the two stored $d$
variables, adding $Z^K$ and the two tagged terminal products
just as in the original construction. The second-system
completion in Section~\ref{s:4} still gives the integral simple
basis of $\ker\alpha$. Splitting $D_a$ gives rank at most $r+1$.
Every affirmative instance now has a normalized solution,
since the different main versions cover all outside primes.

\subsection{Testing a bounded collection of columns}

Choose a prime $q_j\equiv3\bmod4$ dividing each odd part
$E_j/2$. These $l$ primes are distinct and outside $S$.
A rational solution in version $i$ has all its stored
coordinates integral and zero modulo each $q_j$ with $j\ne i$.
The auxiliary coordinates are covered by the tests just proved.
An extra-choice solution has the same property for every $j$,
since $P$ is its scaling integer and $m_1,m_2$ are coprime to
$P$. Thus among any $c_0+1$ rational solutions there is at least
one prime $q_j$ at which their stored coordinates all vanish.
Their computed wires agree modulo that prime.

Suppose $c\le c_0$ and there are $c+1$ nonzero first-pivot
blocks in an equality decomposition. Normalize just those
columns by rational rigidity. Choose the prime common to the
resulting $c+1$ points. Their reductions lie in a space of
dimension $c$, contradicting Lemma~\ref{lem:test}. This proves
the same bound on the number of nonzero pivot blocks as before,
and hence the rank test. No prime selection entered the private
row argument for subrank. The constructions for the two rates
use the kernel basis, the literal equations and the second
pivot, all preserved here. This proves Theorem~\ref{thm:budget}.

The number of versions is fixed before compiling the polynomial
system. The auxiliary slice budget therefore affects the format
in this proof. The assertion gives no uniform treatment of
arbitrarily long powers of this second tensor at their exact
rank thresholds.

\chap{Large witnesses at every positive power}\label{sec:heights}

For an integral rank decomposition let its height be the maximum
absolute value of any entry in any of its three lists of vectors.
For an integral restriction let its height be the maximum absolute
value of the entries of the three maps. These are heights in the
original array coordinates. An especially strong form of growth
occurs even when a search procedure is allowed to choose a
favorable positive power before providing either certificate.

\subsection{Direct readings in the original coordinates}

Suppose an integral input is accepted in the first system, with
a unique possible output $o$. We use the empty programming set
here, so the sole possible authorizing subset is empty. Consider
a decomposition of $T(e)^{[k]}$ of length $r^k$, over $\Z$.
Select the first slot and take any column above a nonzero
first pivot. In the coordinates of the proof of
Theorem~\ref{thm:outputR} its matrix is
\[
                        X\otimes H.
\]
The output wire $w$ is an ordinary row, different from the pivot
rows and the auxiliary unit $u$. Its entry at $(w,u)$ is $eo$
in the normalized matrix $X$. The basis change in the first
mode adds row $b$ to row $a$, hence does not affect this reading.
We may leave all the auxiliary coordinates in their original
bases throughout the extraction. The block $H$ is an integral
nonzero matrix. It follows that an entry of the original
first-two-mode product has absolute value at least $e|o|$.
For the height $h_R$ of any such certificate,
\begin{equation}\label{eq:hR}
                       h_R^2\ge e|o|.
\end{equation}
No estimate on the size of a normalizing denominator is needed
in this argument.

The subrank case needs a different reading. Bounding the entries
of an inverse to a unimodular matrix by minors would introduce a
large dependence on the power. Instead, suppose the second
system accepts with unique possible output $o'$. Let $N$ be
the third restriction map for a full restriction at power $k$.
Every row of $N$ selects a linear combination of the original
slices. One such combination, after undoing the fixed first-mode
row operation in the designated slot, is
\[
                          X'\otimes H'
\]
by Theorem~\ref{thm:outputQ}. Here $H'$ is nonzero and is in
the integral span of the auxiliary slices. We include $k=1$
by allowing the auxiliary tensor to be the scalar one.

For any matrix in the constructed slice module, its ordinary
block entries are precisely the coefficients of the simple
generators attached to that block. Indeed the other generators
vanish there, and each generator attached to one cell restricts
to its own unit on the block. Neither replacing $D_b$ by
$D_b-D_a$ nor the row operation affects these coefficients.
The second system uses no scaling, so the coefficient indexed by
its output wire and $u$ is $o'$. Write $H'$ in the auxiliary
slice basis. Those coefficients are integers, at least one of
them nonzero. By uniqueness in the product basis, the row of
$N$ contains $o'$ times that entire coefficient list. This
proves the dimension-free bound
\begin{equation}\label{eq:hQ}
                          h_Q\ge |o'|
\end{equation}
for the height $h_Q$ of every full restriction.

\subsection{A common growth function}

We give a simultaneous version of a large witness phenomenon
related to Rad\'o's construction~\cite{Rado}. Let $P$ be the
set of positive integers $e$ at which both integral bounds
are attained in one copy. It includes any successful encodings
and may contain many other parameters. Define for $e\in P$
\[
 b(e)=\min\{h:\text{either certificate below exists at height }
                       \le h\},
\]
where the permitted certificates are a length-$r^k$ integral
decomposition or a size-$n^k$ integral restriction of the
grouped power $T(e)^{[k]}$, for any $k\ge1$. The minimum exists
by membership in $P$. For $M\ge1$ define
\[
                   B(M)=\max(\{0\}\cup\{b(e):e\in P,\ e\le M\}).
\]

\begin{theorem}
For every total computable $g:\N\to\N$ we have $B(M)>g(M)$
for all sufficiently large $M$. The assertion holds even
if the maximum is restricted to the jointly successful inputs
of a single fixed computable encoding with empty programming
set, chosen independently of $g$.
\end{theorem}
\begin{proof}
Use a computable bijection $(i,j)\mapsto\langle i,j\rangle$
between pairs of natural numbers and natural numbers. On the
input $x=\langle i,j\rangle$ let both systems request the
output $\varphi_i(x)$ if defined, and no output otherwise.
On negative inputs prescribe failure. This is a fixed pair of
c.e.\ relations. Write $E(i,j)>0$ for its computable injective
encoding on the indicated pairs. We can compute $E$ without
waiting for $\varphi_i$ to halt.

Given $g$, take a program that on input $\langle a,j\rangle$
computes $m=E(a,j+1)$ and returns
\[
                     \left(1+\max_{0\le s\le m} g(s)\right)^2.
\]
Let $i$ be its index. The program is total. In particular, all
$E(i,j)$ are jointly successful. For $M\ge E(i,0)$ let $j$ be
the largest integer with $E(i,j)\le M$. Such a largest index
exists by injectivity, even when the encoding is nonmonotone.
We have $E(i,j+1)>M$. The common output at $E(i,j)$ is strictly
larger than $g(M)^2$. Equations~\eqref{eq:hR} and~\eqref{eq:hQ}
show that both kinds of witness, at \emph{every} positive power,
have height greater than $g(M)$. This proves the claim.
\end{proof}

In the proof, $E$ encodes the universal evaluation relation once.
A program can call the numerical procedure computing $E$ on a
pair containing its own index because that index is supplied
in its input. No circular definition of the parameter is needed.
For a fixed $i$ as in the proof there is of course a computable
way to find certificates on input $j$. The maximum in $B(M)$
ranges over all indices and is measured in the numerical value
of the encoded entry.

\subsection{Recording two independent height requirements}

For arbitrary nonempty output sets of integers $C_A,C_B$ at an
integral input of this encoding with its evaluation programs
replaced by arbitrary enumerators, let $a,b$ be the least
absolute values in the two sets. The same proof gives the
simultaneous bounds $h_R^2\ge ea$ and $h_Q\ge b$. Each reading
produces some output whose absolute value is at least the
corresponding minimum. At any power one may choose a product
of witnesses reading a minimizing output in every slot.
This last assertion concerns the readings alone. Additional
coordinates of a witness, particularly the Diophantine
auxiliaries, may be much larger than the output.

One can force the height growth in just one question while
the other admits computable witnesses on all encoded inputs
at every prescribed power. Use the evaluation relation on
one side and allow just zero unconditionally on the other.
For the unconditional side ordinary enumeration on input
$(x,k)$ then terminates. For the evaluation side the preceding
argument applies verbatim with only its own inequality.

\subsection{Further questions}

The excess of rank in a failed grouped product is bounded above
by the patching estimate in Section~\ref{sec:finite}. It would
be useful to determine whether the excess can be bounded by
a polynomial in the number of factors for a joint universal
construction. A second problem is to quantify the largest
subdiagonal obtainable on a failed product. Full restriction
forces a pair of invertible basis matrices. A smaller restriction
can lose directions in both bases, so the necessity proof does
not immediately give a quantitative upper bound below full size.

The exponent sets in Theorem~\ref{thm:clear} use prime factors
in each programming list. At a prime outside a list, the two
rational completions can intervene independently of the
enumerators, and at a designated prime the common residue
itself is lost after localization. Determining the full set of
successful integer scalars for mixed lists would require
control in this regime as well. Finally the bounded-product
construction leaves open whether comparable elementary
prime selection can suffice for the unrestricted auxiliary
theorem.

\clearpage
\phantomsection

\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{99}

\markboth{References}{References}
\setlength{\itemsep}{7pt}

\bibitem{BD}
R.~W. Brockett and D. Dobkin.
\href{https://doi.org/10.1016/0024-3795(78)90012-5}{On the optimal evaluation of a set of bilinear forms}.
\emph{Linear Algebra Appl.} \textbf{19} (1978), 207--235.

\bibitem{BFS}
J.~F. Buss, G.~S. Frandsen and J.~O. Shallit.
\href{https://doi.org/10.1006/jcss.1998.1608}{The computational complexity of some problems of linear algebra}.
\emph{J. Comput. System Sci.} \textbf{58} (1999), 572--596.

\bibitem{CJZ}
M. Christandl, A.~K. Jensen and J. Zuiddam.
\href{https://arxiv.org/abs/1705.09379}{Tensor rank is not multiplicative under the tensor product}.
arXiv:1705.09379 (2017).

\bibitem{Davis}
M. Davis.
\href{https://doi.org/10.1080/00029890.1973.11993265}{Hilbert's tenth problem is unsolvable}.
\emph{Amer. Math. Monthly} \textbf{80} (1973), 233--269.

\bibitem{DPR}
M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.

\bibitem{Derksen}
H. Derksen.
\href{https://doi.org/10.1080/03081087.2015.1083565}{Matrix completion and tensor rank}.
\emph{Linear Multilinear Algebra} \textbf{64} (2016), 680--685.
\href{https://arxiv.org/abs/1302.2639}{Preprint}.

\bibitem{Derksen2}
H. Derksen.
\href{https://arxiv.org/abs/1406.0080}{On the equivalence between low rank matrix completion and tensor rank}.
arXiv:1406.0080 (2014).

\bibitem{GJ}
T. Gonzalez and J. Ja'Ja'.
\href{https://doi.org/10.1016/0022-0000(80)90006-9}{On the complexity of computing bilinear forms with $\{0,1\}$ constants}.
\emph{J. Comput. System Sci.} \textbf{20} (1980), 77--95.

\bibitem{Hastad}
J. H{\aa}stad.
\href{https://doi.org/10.1016/0196-6774(90)90014-6}{Tensor rank is NP-complete}.
\emph{J. Algorithms} \textbf{11} (1990), 644--654.

\bibitem{HL}
C.~J. Hillar and L.-H. Lim.
\href{https://doi.org/10.1145/2512329}{Most tensor problems are NP-hard}.
\emph{J. ACM} \textbf{60} (2013), article 45.

\bibitem{Mat}
Yu.~V. Matiyasevich.
\href{https://www.mathnet.ru/eng/dan35274}{The Diophantineness of enumerable sets} (Russian).
\emph{Dokl. Akad. Nauk SSSR} \textbf{191} (1970), 279--282.

\bibitem{Poonen}
B. Poonen.
\href{https://math.mit.edu/~poonen/papers/aws2003.pdf}{Hilbert's tenth problem over rings of number-theoretic interest}.
Arizona Winter School lecture notes (2003), Theorem 6.4.

\bibitem{Rado}
T. Rad\'o.
\href{https://doi.org/10.1002/j.1538-7305.1962.tb00480.x}{On non-computable functions}.
\emph{Bell System Tech. J.} \textbf{41} (1962), 877--884.

\bibitem{SS}
M. Schaefer and D. \v{S}tefankovi\v{c}.
\href{https://doi.org/10.1007/s00224-017-9800-y}{The complexity of tensor rank}.
\emph{Theory Comput. Syst.} \textbf{62} (2018), 1161--1174.

\bibitem{Sheshadri}
K. Sheshadri.
\href{https://arxiv.org/abs/2612.00999}{Coefficient-space computation and arithmetic tensor complexity: deterministic algorithms, integral descent, and smoothability}.
arXiv:2612.00999 (2026).

\bibitem{Shitov}
Y. Shitov.
\href{https://arxiv.org/abs/1611.01559}{How hard is the tensor rank?}
arXiv:1611.01559 (2016).

\bibitem{Remarks}
Y. Shitov.
\href{https://doi.org/10.2140/pjm.2025.334.143}{Several remarks on tensor rank computation}.
\emph{Pacific J. Math.} \textbf{334} (2025), 143--151.

\bibitem{Strassen}
V. Strassen.
\href{https://doi.org/10.1515/crll.1988.384.102}{The asymptotic spectrum of tensors}.
\emph{J. Reine Angew. Math.} \textbf{384} (1988), 102--152.

\bibitem{Turing}
A.~M. Turing.
\href{https://doi.org/10.1112/plms/s2-42.1.230}{On computable numbers, with an application to the Entscheidungsproblem}.
\emph{Proc. London Math. Soc.} (2) \textbf{42} (1937), 230--265.


\bibitem{BV}
R.~C. Vaughan.
\href{https://personal.science.psu.edu/rcv4/Bombieri.pdf}{The Bombieri--Vinogradov theorem}.
Lecture notes, Pennsylvania State University.

\bibitem{Dimitrov}
S.~I. Dimitrov.
\href{https://arxiv.org/abs/2011.03967}{A ternary Diophantine inequality by primes with one of the form $p=x^2+y^2+1$}.
arXiv:2011.03967v5 (2025).

\bibitem{DMZ}
H. Derksen, V. Makam and J. Zuiddam.
\href{https://arxiv.org/abs/2205.15168}{Subrank and optimal reduction of scalar multiplications to generic tensors}.
arXiv:2205.15168 (2022).

\bibitem{Hanke}
J. Hanke.
\href{https://web.math.princeton.edu/~jonhanke/Web-02/Ternary-QF-Survey/Ternary-QF-Survey.pdf}{Some recent results about (ternary) quadratic forms}.
Survey, especially Section 3.1.

\bibitem{OneEntry}
D. Ganz (contributor).
\emph{Undecidable integral tensor rank with one variable entry}.
\href{https://hexagonmath.org/2612.02756}{Hexagon 2612.02756v1} (16 December 2026).

\bibitem{Pell}
G.~H. Hardy and E.~M. Wright.
\emph{An Introduction to the Theory of Numbers}.
Sixth edition, revised by D.~R. Heath-Brown and J.~H. Silverman.
Oxford University Press, 2008.

\bibitem{Serre}
J.-P. Serre.
\emph{A Course in Arithmetic}.
Graduate Texts in Mathematics 7, Springer, 1973.
Chapters II--IV.

\bibitem{SP}
R. Schulze-Pillot.
\href{https://www.math.uni-sb.de/ag/schulze/Talks/schulzepillot_beijing_2012_handout.pdf}{Representation of quadratic forms}.
Lecture in Beijing, 27 September 2012.

\end{thebibliography}
\endgroup
\end{document}